\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb}

\numberwithin{equation}{section}

\title[Artin $L$-Functions of Hyperk\"ahler Varieties]{Cyclotomic Decomposition of N\'eron--Severi Representations and Artin $L$-Functions of Hyperk\"ahler Varieties}

\author{Song Fei}
\address{Institute of Theoretical Physics, Grand Genius Group, Beijing, China}
\email{songfei19860810@163.com}


\begin{document}

\begin{abstract}
For a smooth projective variety \(X/\mathbb{Q}\) with a faithful cyclic automorphism group \(\mu_m=\langle\psi\rangle\) and an optional commuting finite subgroup \(G\subset\mathrm{Aut}(X_{\mathbb{Q}})\), we decompose \(V_{\mathrm{alg}}:=c_1\bigl(\mathrm{NS}(X_{\overline{\mathbb{Q}}})\otimes_{\mathbb{Z}}\overline{\mathbb{Q}}_\ell\bigr)\subset H^2(X_{\overline{\mathbb{Q}}},\overline{\mathbb{Q}}_\ell(1))\) into cyclotomic sectors when \(\psi\in\mathrm{Aut}(X_{\mathbb{Q}})\) (Case~A) or induced Galois-orbit sectors when \(\mu_m\) acts as a multiplicative group scheme (Case~B), refined into an isotypic grid under \(G\). This yields Artin \(L\)-function factorisations, splitting-field obstructions, Frobenius trace vanishing, totient pole bounds, and Schur-multiplicity pole quantisation at \(s=1\). For projective hyperk\"ahler varieties with a faithful Case~B action of order \(m\ge 2\) and non-symplectic order \(d_*\mid m\), this confines the transcendental complement to the single orbit of order \(d_*\) (and one grid cell under symplectic \(G\)), yielding intermediate cyclotomic obstructions in the N\'eron--Severi splitting field \(F/\mathbb{Q}\) and a multi-level totient sandwich for \(\mathrm{ord}_{s=1}L(V_{\mathrm{alg}},s)\). Whenever \(b_2(X)>3\), Andr\'e's theorem on the codimension-one Tate conjecture further renders all orbit-sector Galois invariants in \(H^2(X_{\overline{\mathbb{Q}}},\overline{\mathbb{Q}}_\ell(1))\) purely algebraic. For generalised Kummer fourfolds with odd prime-order Case~B non-symplectic actions, we enumerate all admissible ranks (\(m\in\{3,5,7\}\)), classify the dihedral and projective Galois images on the non-trivial orbit sector (excluding \(S_4\) and \(A_5\)), and prove unconditional holomorphy of \(L(V_{\mathrm{alg}},s)\) on \(\mathbb{C}\setminus\{1\}\) when \(m\in\{5,7\}\) or \(m=3\) with \(\psi\)-invariant rank \(r_0\le 3\). Explicit \(\mathbb{Q}\)-models realise all four dihedral images for minimal Picard rank jump \(2\) and attain both sandwich extremes, while a mixed-type model forces an intermediate cyclotomic subfield of \(F\) strictly larger than the transcendental sector field.
\end{abstract}

\maketitle
\section{Introduction}

For a smooth projective variety \(X\) defined over \(\mathbb{Q}\), the Galois action on its N\'eron--Severi group encodes fundamental arithmetic invariants of algebraic cycles. Via the \(G_{\mathbb{Q}}\)-equivariant \'etale first Chern class map \(c_1\colon\mathrm{NS}(X_{\overline{\mathbb{Q}}})\otimes_{\mathbb{Z}}\overline{\mathbb{Q}}_\ell\hookrightarrow H^2(X_{\overline{\mathbb{Q}}},\overline{\mathbb{Q}}_\ell(1))\) [24, 25, 26], the algebraic subspace \(V_{\mathrm{alg}}:=c_1(\mathrm{NS}(X_{\overline{\mathbb{Q}}})\otimes_{\mathbb{Z}}\overline{\mathbb{Q}}_\ell)\) admits a \(G_{\mathbb{Q}}\)-equivariant transcendental complement \(V_{\mathrm{tr}}\) (for instance via a \(\mathbb{Q}\)-rational ample Lefschetz pairing).\par
Because \(G_{\mathbb{Q}}=\mathrm{Gal}(\overline{\mathbb{Q}}/\mathbb{Q})\) acts on the discrete N\'eron--Severi lattice through a finite Galois quotient \(\mathrm{Gal}(F/\mathbb{Q})\), the attached \(L\)-function \(L(V_{\mathrm{alg}},s)\) is of Artin type, and its pole order at \(s=1\) equals \(\dim_{\overline{\mathbb{Q}}_\ell}V_{\mathrm{alg}}^{G_{\mathbb{Q}}}\) [17, 19]. In families carrying rich finite automorphism groups---such as symmetric complete intersections, toric hypersurfaces [2, 8, 9], or hyperk\"ahler varieties with non-symplectic symmetries [3, 5, 6, 16]---the geometric action of \(\mathrm{Aut}(X_{\overline{\mathbb{Q}}})\) and the arithmetic action of \(G_{\mathbb{Q}}\) on \(\mathrm{NS}(X_{\overline{\mathbb{Q}}})\) interact non-trivially. \par
When a geometric automorphism (especially a non-symplectic one) is defined over a cyclotomic field and is twisted by \(G_{\mathbb{Q}}\), how does this rigidly constrain the splitting field \(F/\mathbb{Q}\) of \(\mathrm{NS}(X_{\overline{\mathbb{Q}}})\), the finite Galois image, and the pole order and holomorphy of \(L(V_{\mathrm{alg}},s)\)? \par 
In Sections~2--4 we establish a general representation-theoretic framework valid for arbitrary smooth projective varieties \(X/\mathbb{Q}\) equipped with a faithful cyclic action \(\mu_m=\langle\psi\rangle\). According to the field of definition of \(\psi\), we distinguish two arithmetic regimes (Definition~2.1): \textbf{Case~A}, where \(\psi\in\mathrm{Aut}(X_{\mathbb{Q}})\) (an action of the constant group scheme \((\mathbb{Z}/m\mathbb{Z})_{\mathbb{Q}}\)), and \textbf{Case~B}, where \(\psi\) is defined over \(K=\mathbb{Q}(\zeta_m)\) with the Galois representation \(\rho_\ell\) satisfying \(\rho_\ell(\sigma)\psi\rho_\ell(\sigma)^{-1}=\psi^{\chi(\sigma)}\) for the cyclotomic character \(\chi\) (an action of the multiplicative group scheme \(\mu_m\)). In Case~A each cyclotomic projector \(P_k\) cuts out a \(G_{\mathbb{Q}}\)-stable sector \(V_{\mathrm{alg}}[\zeta_m^k]\). In Case~B the Galois group permutes the sectors via \(P_k\mapsto P_{\chi(\sigma)^{-1}k}\); summing over each \(\operatorname{Im}(\chi)\)-orbit \([k]\subset\mathbb{Z}/m\mathbb{Z}\) yields \(G_{\mathbb{Q}}\)-stable orbit sectors \(V_{\mathrm{alg}}[[k]]\) canonically isomorphic to induced representations \(\operatorname{Ind}_{G_{K_k}}^{G_{\mathbb{Q}}}(V_{\mathrm{alg}}[\zeta_m^k])\) over the intermediate cyclotomic field \(K_k=\mathbb{Q}(\zeta_{d_k})\), where \(d_k:=m/\gcd(m,k)\) (Proposition~2.6). This induced structure produces three immediate arithmetic controls: a splitting-field obstruction forcing \(\mathbb{Q}(\zeta_{d_k})\subset F\) whenever \(V_{\mathrm{alg}}[[k]]\neq 0\) (Corollary~2.7), Frobenius trace vanishing at good primes \(p\nmid m\ell\) with \(p\not\equiv 1\pmod{d_k}\) (Lemma~2.9), and a totient upper bound \(\mathrm{ord}_{s=1}L(V_{\mathrm{alg}}[[k]],s)\le\frac{1}{\varphi(d_k)}\dim_{\overline{\mathbb{Q}}_\ell}V_{\mathrm{alg}}[[k]]\) on each orbit's pole order at \(s=1\) (Proposition~3.4).\par
Adjoining a commuting finite subgroup \(G\subset\mathrm{Aut}(X_{\mathbb{Q}})\) refines the sectors into a two-parameter isotypic grid indexed by the irreducible representations \(\rho\in\widehat{G}\); by Schur's lemma, each grid \(L\)-function is a \((\dim\rho)\)-th power and its pole order at \(s=1\) is quantised in multiples of \(\dim\rho\) (Propositions~4.4--4.5 and Theorem~4.6). Building on classical explicit character decompositions for Fermat varieties and Dwork \(K3\) surfaces [10, 20, 21, 22, 23], Sections~2--4 package both constant and multiplicative group-scheme actions (Cases~A and~B) together with commuting non-abelian symmetries \(G\) into a uniform representation-theoretic setup, isolating the splitting-field, trace, and pole-order constraints needed for our arithmetic-geometric applications. \par We next apply this framework primarily to projective hyperk\"ahler varieties \(X/\mathbb{Q}\), contrasted with a Case~A Calabi--Yau threefold. Our main arithmetic-geometric results are threefold:
\begin{enumerate} \item \textbf{Composite-order Hodge stratification and single-cell confinement (Section~5.3, specialising to odd prime order in Section~5.1).} For a projective hyperk\"ahler variety \(X/\mathbb{Q}\) with a faithful Case~B action of \(\mu_m\) of arbitrary order \(m\ge 2\) and non-symplectic order \(d_*\mid m\) on \(H^{2,0}(X)\), each orbit projector \(P_{[k]}\) has rational coefficients (via cyclotomic traces) and thus acts as an endomorphism of the rational Hodge structure \(H^2(X,\mathbb{Q})\). Minimality of the transcendental lattice \(T(X)_{\mathbb{Q}}\) confines \(V_{\mathrm{tr}}\) to the unique orbit \([k_*]\) of order \(d_*\) and forces every other orbit (\(d_k\neq d_*\)) to be purely algebraic (Theorem~5.5). Consequently, every non-zero algebraic orbit with \(d_k\notin\{1,2,d_*\}\) imposes an intermediate cyclotomic obstruction \(\mathbb{Q}(\zeta_{d_k})\subset F\)---in the mixed-type regime \(1<d_*<m\), potentially strictly larger than \(\mathbb{Q}(\zeta_{d_*})\)---while the global pole order obeys a multi-level totient sandwich (5.4). When a commuting finite group \(G\subset\mathrm{Aut}(X_{\mathbb{Q}})\) of symplectic automorphisms is present, \(V_{\mathrm{tr}}\) is confined to the single grid cell \(([k_*],\mathbf{1})\), and every multiplicity-one algebraic cell satisfies an all-or-nothing pole dichotomy in \(\{0,\dim\rho\}\) (Proposition~5.6). Combining this with Andr\'e's theorem on the codimension-one Tate conjecture for projective hyperk\"ahler varieties with \(b_2(X)>3\) [1] eliminates \(V_{\mathrm{tr}}^{G_{\mathbb{Q}}}\) and \(V_{\mathrm{tr}}^{G_{K_{k_*}}}\), rendering the Galois invariants of every orbit sector in \(H^2(X_{\overline{\mathbb{Q}}},\overline{\mathbb{Q}}_\ell(1))\) purely algebraic (Theorems~5.1(2) and~5.5(3)); by contrast, symplectic automorphisms exhibit a reversed Hodge allocation (Proposition~5.2). (In the four-dimensional generalised Kummer case, Floccari--Varesco [11], building on Markman [15], further establish the Tate conjecture in all codimensions.)\par
\item \textbf{Rank enumeration, Galois image classification, and unconditional holomorphy for generalised Kummer fourfolds (Section~5.4).} Lattice-theoretic classifications over \(\mathbb{C}\) [5, 16] control only the geometric Picard rank jump \(\Delta_\psi=\rho(X_{\overline{\mathbb{Q}}})-r_0\) over \(\overline{\mathbb{Q}}\), where \(r_0:=\operatorname{rank}H^2(X,\mathbb{Z})^\psi\), leaving the arithmetic Galois action over \(\mathbb{Q}\) undetermined. Exploiting \(b_2(X)=7\) and the \(G_{\mathbb{Q}}\)-invariance and negative definiteness of the Beauville--Bogomolov--Fujiki quadratic form \(q_X\) on the orthogonal complement \(H_0^\perp\) of an averaged \(\mathbb{Q}\)-rational ample class \(H_0\), we restrict odd prime-order Case~B non-symplectic automorphisms to \(m\in\{3,5,7\}\) and enumerate all admissible pairs \((r_0,\Delta_\psi)\) (Proposition~5.8; in particular \(m=7\) forces \(r_0=1\), \(\Delta_\psi=0\), \(F=\mathbb{Q}\), and \(L(V_{\mathrm{alg}},s)=\zeta(s)\), while \(m=5\) forces \(r_0=3\), \(\Delta_\psi=0\)). For \(m=3\) and \(\Delta_\psi>0\), the \(K\)-rationality of \(P_1\in K[\mu_3]\) (\(K=\mathbb{Q}(\zeta_3)\)) yields a \(K\)-linear \(G_K\)-representation \(\varrho_1\) of dimension \(\Delta_\psi/2\in\{1,2\}\). When \(\Delta_\psi=2\), negative definiteness in \(O(2,\mathbb{R})\) forces the \(G_{\mathbb{Q}}\)-image on \(V_{\mathrm{alg}}[[1]]\) to be dihedral \(D_e\) with \(e\mid 6\); when \(\Delta_\psi=4\), the inertness of \(2\) in \(\mathbb{Q}(\zeta_3)\) yields a \(2\)-adic valuation obstruction excluding projective elements of order \(4\) (hence ruling out \(S_4\) alongside \(A_5\)) and restricting the projective \(G_K\)-image to \(\{C_1,C_2,C_3,C_6,D_2,D_3,D_6,A_4\}\) (Proposition~5.9). Coupling this classification with Hecke \(L\)-functions and Langlands' base-change theorem for \(\mathrm{GL}_2\) [14] in the \(A_4\) case establishes unconditional holomorphy of \(L(V_{\mathrm{alg}},s)\) and of every orbit \(L\)-function on \(\mathbb{C}\setminus\{1\}\) whenever \(m\in\{5,7\}\) or \(m=3\) with \(r_0\le 3\) (which covers all \(\Delta_\psi>0\)), with \(L(V_{\mathrm{alg}}[[1]],s)\) entire in the tetrahedral case (Theorem~5.10).\par
\item \textbf{Explicit \(\mathbb{Q}\)-models and a Case~A Calabi--Yau contrast (Sections~5.2 and~5.5).} Using Beauville's equivariant decomposition [3] for \(X=\mathrm{Kum}_2(E_a\times E_b)/\mathbb{Q}\) with \(E_c\colon y^2=x^3+c\) and its standard CM automorphisms \(\alpha_3,\alpha_6\) of orders \(3\) and \(6\), we construct two explicit \(\mathbb{Q}\)-families. For \(m=d_*=3\) with \(\psi=\alpha_3\times\mathrm{id}\), the models realise all four dihedral images \(D_1,D_2,D_3,D_6\) for \(\Delta_\psi=2\) and attain both extremes of the sandwich bound, while replacing \(E_b\) by a non-isogenous elliptic curve realises \(\Delta_\psi=0\) and \(F=\mathbb{Q}\) (Proposition~5.11). For the mixed-type action \(\psi=\alpha_6\times\alpha_3\) of composite order \(m=6\) and non-symplectic order \(d_*=2\), the purely algebraic intermediate orbit of order \(d_1=6\) forces \(\mathbb{Q}(\zeta_6)\subset F\) strictly above the transcendental sector field \(\mathbb{Q}\), and the multi-level sandwich bound is sharp at both ends (Proposition~5.12). By contrast, in Case~A, Example~5.4 analyses a Picard-rank-\(3\) Calabi--Yau threefold with a \(\mathbb{Q}\)-defined cyclic factor permutation admitting both a split realisation (pole order \(3\)) and a Weil-restriction twisted realisation recovering a cubic Dedekind zeta function (pole order \(1\)); when the full permutation group \(G=S_3\) is preserved over \(\mathbb{Q}\), Proposition~5.6(2) rules out the intermediate pole order \(2\), while integral lattice rigidity on \(\mathrm{NS}(X_{\overline{\mathbb{Q}}})\) forces pole order \(3\) (Remark~5.7). \end{enumerate}
\par Finally, Section~6 records the weight-\(0\) functional equation for the completed sector Artin \(L\)-functions and outlines extensions to the transcendental complement \(V_{\mathrm{tr}}\) and higher-dimensional hyperk\"ahler varieties. 

\section{Symmetry-Adapted Cyclotomic Framework and Algebraic Preparation}

\subsection{Notations and Geometric Setting}

Let \(X\) be a smooth projective variety over \(\mathbb{Q}\). Fix a prime \(\ell\) and an algebraic closure \(\overline{\mathbb{Q}}_\ell\) of \(\mathbb{Q}_\ell\). Write \[ V_{\mathrm{alg}} := c_1\bigl(\mathrm{NS}(X_{\overline{\mathbb{Q}}}) \otimes_{\mathbb{Z}} \overline{\mathbb{Q}}_\ell\bigr) \subset H^2(X_{\overline{\mathbb{Q}}}, \overline{\mathbb{Q}}_\ell(1)), \] where \(\mathrm{NS}(X_{\overline{\mathbb{Q}}})\) denotes the N\'eron--Severi group of \(X_{\overline{\mathbb{Q}}}\) modulo torsion and \[ c_1\colon \mathrm{NS}(X_{\overline{\mathbb{Q}}})\otimes_{\mathbb{Z}}\overline{\mathbb{Q}}_\ell \hookrightarrow H^2(X_{\overline{\mathbb{Q}}},\overline{\mathbb{Q}}_\ell(1)) \] is the \(G_{\mathbb{Q}}\)-equivariant \'etale first Chern class map [24, 25, 26]. By the theorem of the base [24, 26], \(\mathrm{NS}(X_{\overline{\mathbb{Q}}})\) is a finitely generated free abelian group of rank \(\rho(X_{\overline{\mathbb{Q}}})=\dim_{\overline{\mathbb{Q}}_\ell}V_{\mathrm{alg}}\). The absolute Galois group \(G_{\mathbb{Q}}=\mathrm{Gal}(\overline{\mathbb{Q}}/\mathbb{Q})\) acts continuously on \(H^2(X_{\overline{\mathbb{Q}}},\overline{\mathbb{Q}}_\ell(1))\) via a representation \(\tilde\rho_\ell\), and on \(V_{\mathrm{alg}}\) through its restriction \(\rho_\ell\colon G_{\mathbb{Q}}\to\mathrm{Aut}(V_{\mathrm{alg}})\) with finite image (Lemma~3.1), so that the attached global \(L\)-function \(L(V_{\mathrm{alg}},s)\) is of Artin type. \par
Throughout the paper, the generator \(\psi\) of a cyclic group of geometric automorphisms acts on\\
\(H^2(X_{\overline{\mathbb{Q}}},\overline{\mathbb{Q}}_\ell(1))\) (and on \(V_{\mathrm{alg}}\)) via pullback; we denote the induced linear operator on cohomology by the same symbol \(\psi\) (writing \(\psi^*\) when emphasizing pullback on differential forms or cycle classes). Since geometric automorphisms preserve algebraic divisor classes and \(c_1\) is \(G_{\mathbb{Q}}\)-equivariant, \(V_{\mathrm{alg}}\) is stable under both \(G_{\mathbb{Q}}\) and \(\mathrm{Aut}(X_{\overline{\mathbb{Q}}})\).

\bigskip \noindent\textbf{Definition 2.1.} Assume that \(X\) admits a faithful action of a finite cyclic group \(\mu_m=\langle\psi\rangle\) of order \(m\) by geometric automorphisms. We distinguish two cases according to the field of definition of the generator \(\psi\): \begin{itemize} \item \textbf{Case A.} The automorphism \(\psi\) is defined over \(\mathbb{Q}\), i.e., \(\psi\in\mathrm{Aut}(X_{\mathbb{Q}})\). \item \textbf{Case B.} The generator \(\psi\) is defined over the cyclotomic field \(K=\mathbb{Q}(\zeta_m)\) (where \(\zeta_m\) is a primitive \(m\)-th root of unity), and \(G_{\mathbb{Q}}\) acts on \(\langle\psi\rangle\) via the cyclotomic character \(\chi\colon\mathrm{Gal}(\mathbb{Q}(\zeta_m)/\mathbb{Q})\xrightarrow{\sim}(\mathbb{Z}/m\mathbb{Z})^\times\) (composed with the canonical projection \(G_{\mathbb{Q}}\to\mathrm{Gal}(\mathbb{Q}(\zeta_m)/\mathbb{Q})\), so that \({}^\sigma\psi=\psi^{\chi(\sigma)}\)). The induced action on the full second \'etale cohomology satisfies the conjugation relation \[ \tilde\rho_\ell(\sigma)\psi\tilde\rho_\ell(\sigma)^{-1}=\psi^{\chi(\sigma)} \] (and hence \(\rho_\ell(\sigma)\psi\rho_\ell(\sigma)^{-1}=\psi^{\chi(\sigma)}\) on \(V_{\mathrm{alg}}\)). \end{itemize}
\medskip \noindent\textit{Note.} Case~A corresponds to an action of the constant group scheme \((\mathbb{Z}/m\mathbb{Z})_{\mathbb{Q}}\) on \(X/\mathbb{Q}\); Case~B corresponds to an action of the multiplicative group scheme \(\mu_m\) on \(X/\mathbb{Q}\). We retain the notation \(\mu_m=\langle\psi\rangle\) in both cases.

\medskip Fixing an embedding \(\overline{\mathbb{Q}}\hookrightarrow\mathbb{C}\), we write \(H^2(X,\mathbb{Z})\) as shorthand for the Betti cohomology \(H^2(X(\mathbb{C}),\mathbb{Z})\), whose \(\ell\)-adic extension of scalars is identified with \'etale cohomology via Artin's comparison isomorphism.

\subsection{Cyclotomic Group Actions and Projections}

The two arithmetic regimes of Definition~2.1 induce corresponding decompositions of \(V_{\mathrm{alg}}\) via the group algebra of \(\mu_m\).

\bigskip \noindent\textbf{Definition 2.2.} Fix an embedding \(\iota\colon\mathbb{Q}(\zeta_m)\hookrightarrow\overline{\mathbb{Q}}_\ell\) and identify \(\zeta_m\) with \(\iota(\zeta_m)\). The group-algebra idempotents associated with \(\mu_m=\langle\psi\rangle\) are \[ P_k:=\frac1m\sum_{j=0}^{m-1}\zeta_m^{-kj}\psi^j,\qquad k\in\mathbb{Z}/m\mathbb{Z}. \] Restricting to \(V_{\mathrm{alg}}\) yields the direct-sum decomposition into cyclotomic sectors \[ V_{\mathrm{alg}}=\bigoplus_{k\in\mathbb{Z}/m\mathbb{Z}}V_{\mathrm{alg}}[\zeta_m^k],\qquad V_{\mathrm{alg}}[\zeta_m^k]:=P_k\,V_{\mathrm{alg}}. \] The idempotents \(\{P_k\}_{k\in\mathbb{Z}/m\mathbb{Z}}\) are pairwise orthogonal (\(P_kP_r=\delta_{kr}P_k\)) and sum to the identity. Changing the embedding \(\iota\) permutes the individual indices \(k\in\mathbb{Z}/m\mathbb{Z}\) by an element of \((\mathbb{Z}/m\mathbb{Z})^\times\), while preserving each Galois orbit \([k]\) (Lemma~2.5) and the collection of sector invariants.

\bigskip \noindent\textbf{Remark 2.3.} The orthogonality of the projectors \(P_k\) in Definition~2.2 is algebraic (group-algebra) orthogonality, which yields a vector-space direct sum. If in addition \(V_{\mathrm{alg}}\) carries a non-degenerate symmetric bilinear form \(\langle\cdot,\cdot\rangle\) preserved by \(\mathrm{Aut}(X_{\overline{\mathbb{Q}}})\) (such as the intersection pairing on a surface or the Beauville--Bogomolov--Fujiki form on a hyperk\"ahler variety [3]), then \[ \langle v_k,v_r\rangle=\langle\psi v_k,\psi v_r\rangle=\zeta_m^{k+r}\langle v_k,v_r\rangle \] for all \(v_k\in V_{\mathrm{alg}}[\zeta_m^k]\) and \(v_r\in V_{\mathrm{alg}}[\zeta_m^r]\). Thus the sectors are orthogonal with respect to \(\langle\cdot,\cdot\rangle\) whenever \(k+r\not\equiv 0\pmod{m}\), whereas \(V_{\mathrm{alg}}[\zeta_m^k]\) pairs non-degenerately with the dual sector \(V_{\mathrm{alg}}[\zeta_m^{-k}]\). In Case~B one has \(-1\in\operatorname{Im}(\chi)=(\mathbb{Z}/m\mathbb{Z})^\times\), so every Galois orbit \([k]\) is closed under \(r\mapsto -r\) (i.e., \([-k]=[k]\)). Consequently, the orbit decomposition \(V_{\mathrm{alg}}=\bigoplus_{[k]}V_{\mathrm{alg}}[[k]]\) of Lemma~2.5 is a pairwise orthogonal direct sum with respect to any \(\mathrm{Aut}(X_{\overline{\mathbb{Q}}})\)-invariant bilinear form.

\bigskip The action of \(G_{\mathbb{Q}}\) on the projectors depends on the case.

\medskip
\noindent\textbf{Lemma 2.4.} Let \(\sigma\in G_{\mathbb{Q}}\). \begin{enumerate} \item[\textup{(1)}] In Case~A, \(\rho_\ell(\sigma)P_k\rho_\ell(\sigma)^{-1}=P_k\) for all \(k\in\mathbb{Z}/m\mathbb{Z}\), and each sector \(V_{\mathrm{alg}}[\zeta_m^k]\) is a \(G_{\mathbb{Q}}\)-subrepresentation. \item[\textup{(2)}] In Case~B, \(\rho_\ell(\sigma)P_k\rho_\ell(\sigma)^{-1}=P_{\chi(\sigma)^{-1}k}\) for all \(k\in\mathbb{Z}/m\mathbb{Z}\). Each sector \(V_{\mathrm{alg}}[\zeta_m^k]\) is stable under \(G_K=\mathrm{Gal}(\overline{\mathbb{Q}}/K)\), while \(G_{\mathbb{Q}}\) permutes the sectors according to the action of \(\operatorname{Im}(\chi)\) on \(\mathbb{Z}/m\mathbb{Z}\). \end{enumerate}
\medskip \noindent\textbf{Proof.} Since \(\rho_\ell(\sigma)\) is \(\overline{\mathbb{Q}}_\ell\)-linear, it fixes the scalars \(\zeta_m^{-kj}\in\overline{\mathbb{Q}}_\ell\). In Case A, \(\psi\in\mathrm{Aut}(X_{\mathbb{Q}})\) commutes with \(\rho_\ell(\sigma)\) and hence with each \(P_k\), yielding (1). In Case B, substituting \(\rho_\ell(\sigma)\psi^j\rho_\ell(\sigma)^{-1}=\psi^{\chi(\sigma)j}\) from Definition~2.1 into \(P_k\) and re-indexing via \(j'\equiv\chi(\sigma)j\pmod{m}\) gives \[ \rho_\ell(\sigma)P_k\rho_\ell(\sigma)^{-1}=\frac{1}{m}\sum_{j'=0}^{m-1}\zeta_m^{-(\chi(\sigma)^{-1}k)j'}\psi^{j'}=P_{\chi(\sigma)^{-1}k}, \] which maps \(V_{\mathrm{alg}}[\zeta_m^k]\) onto \(V_{\mathrm{alg}}[\zeta_m^{\chi(\sigma)^{-1}k}]\) and fixes it when \(\sigma\in G_K\). \textbf{Q.E.D.}

\bigskip In Case~B the individual sectors are permuted, so one groups them into Galois orbits.

\medskip \noindent\textbf{Lemma 2.5.} In Case B, for each \(k\in\mathbb{Z}/m\mathbb{Z}\) let \([k]:=\{\chi(\sigma)k\mid\sigma\in G_{\mathbb{Q}}\}\subset\mathbb{Z}/m\mathbb{Z}\) denote its Galois orbit under \(\operatorname{Im}(\chi)\), and set \(P_{[k]}:=\sum_{r\in[k]}P_r\). Then \(P_{[k]}\) commutes with \(\rho_\ell(G_{\mathbb{Q}})\), each orbit sector \[ V_{\mathrm{alg}}[[k]]:=P_{[k]}\,V_{\mathrm{alg}}=\bigoplus_{r\in[k]}V_{\mathrm{alg}}[\zeta_m^r] \] is a \(G_{\mathbb{Q}}\)-subrepresentation, and \(V_{\mathrm{alg}}=\bigoplus_{[k]}V_{\mathrm{alg}}[[k]]\) as \(G_{\mathbb{Q}}\)-representations.

\medskip \noindent\textbf{Proof.} Since multiplication by \(\chi(\sigma)^{-1}\) permutes \([k]\), Lemma~2.4(2) gives\\
\(\rho_\ell(\sigma)P_{[k]}\rho_\ell(\sigma)^{-1}=\sum_{r\in[k]}P_{\chi(\sigma)^{-1}r}=P_{[k]}\), and pairwise orthogonality of \(\{P_r\}\) passes directly to \(\{P_{[k]}\}\). \textbf{Q.E.D.}

\bigskip Each orbit sector is induced from a single cyclotomic sector over an intermediate cyclotomic field.

\medskip \noindent\textbf{Proposition 2.6.} In Case B, for each \(k\in\mathbb{Z}/m\mathbb{Z}\), set \(d_k:=m/\gcd(m,k)\) and \(K_k:=\mathbb{Q}(\zeta_{d_k})\subset K\). There is a canonical isomorphism of \(G_{\mathbb{Q}}\)-representations \[ V_{\mathrm{alg}}[[k]]\cong\operatorname{Ind}_{G_{K_k}}^{G_{\mathbb{Q}}}\bigl(V_{\mathrm{alg}}[\zeta_m^k]\bigr), \qquad \dim_{\overline{\mathbb{Q}}_\ell}V_{\mathrm{alg}}[[k]]=\varphi(d_k)\cdot\dim_{\overline{\mathbb{Q}}_\ell}V_{\mathrm{alg}}[\zeta_m^k]. \]

\medskip \noindent\textbf{Proof.} By Lemma~2.4(2), \(G_{\mathbb{Q}}\) transitively permutes the summands \(\{V_{\mathrm{alg}}[\zeta_m^r]\}_{r\in[k]}\). If \(V_{\mathrm{alg}}[\zeta_m^k]=0\), then \(V_{\mathrm{alg}}[[k]]=0\) and the claim is trivial. Otherwise, since \(\zeta_m^k\) is a primitive \(d_k\)-th root of unity generating \(K_k\), one has \(\chi(\sigma)^{-1}k\equiv k\pmod{m}\) if and only if \(\chi(\sigma)\equiv 1\pmod{d_k}\), i.e., \(\sigma\in G_{K_k}\). Thus \(G_{K_k}\) is the stabiliser of \(V_{\mathrm{alg}}[\zeta_m^k]\) in \(G_{\mathbb{Q}}\), and standard induction criteria [19] yield the isomorphism and dimension formula \([G_{\mathbb{Q}}:G_{K_k}]=[K_k:\mathbb{Q}]=\varphi(d_k)\). \textbf{Q.E.D.}

\bigskip The induced structure immediately yields a splitting-field obstruction.

\medskip \noindent\textbf{Corollary 2.7.} In Case B, let \(F/\mathbb{Q}\) be the Galois splitting field of \(\mathrm{NS}(X_{\overline{\mathbb{Q}}})\) (i.e., the fixed field of \(G_F=\ker\rho_\ell\)). If \(V_{\mathrm{alg}}[[k]]\neq 0\), then \(\mathbb{Q}(\zeta_{d_k})\subset F\); equivalently, if \(\mathbb{Q}(\zeta_{d_k})\not\subset F\), then \(V_{\mathrm{alg}}[[k]]=0\).

\medskip \noindent\textbf{Proof.} Suppose \(V_{\mathrm{alg}}[[k]]\neq 0\); by Proposition~2.6 this is equivalent to \(V_{\mathrm{alg}}[\zeta_m^k]\neq 0\). If \(\sigma\in G_F\), Lemma~2.4(2) forces \(P_k=\rho_\ell(\sigma)P_k\rho_\ell(\sigma)^{-1}=P_{\chi(\sigma)^{-1}k}\) on \(V_{\mathrm{alg}}\). By projector orthogonality (\(P_kP_{\chi(\sigma)^{-1}k}=0\) if \(\chi(\sigma)^{-1}k\not\equiv k\)), one has \(\chi(\sigma)^{-1}k\equiv k\pmod{m}\) for all \(\sigma\in G_F\), so \(G_F\subset G_{K_k}\) and \(K_k=\mathbb{Q}(\zeta_{d_k})\subset F\). \textbf{Q.E.D.}

\bigskip We next record the Frobenius traces on sectors and orbits.

\medskip \noindent\textbf{Definition 2.8.} Let \(p\neq\ell\) be a prime of good reduction for \(X\) (so that, by the smooth and proper base change theorem, the inertia subgroup \(I_p\) acts trivially on \(H^2(X_{\overline{\mathbb{Q}}},\overline{\mathbb{Q}}_\ell(1))\) and hence \(p\) is unramified in the splitting field \(F/\mathbb{Q}\) of \(\mathrm{NS}(X_{\overline{\mathbb{Q}}})\)), or more generally any prime \(p\neq\ell\) unramified in \(F/\mathbb{Q}\). The sector and orbit Frobenius traces are \[ a_p(k):=\operatorname{Tr}\bigl(\rho_\ell(\mathrm{Frob}_p)\circ P_k\bigm|V_{\mathrm{alg}}\bigr)\quad\text{(Case A)}, \qquad a_p([k]):=\operatorname{Tr}\bigl(\rho_\ell(\mathrm{Frob}_p)\circ P_{[k]}\bigm|V_{\mathrm{alg}}\bigr)\quad\text{(Case B)}, \] where \(\mathrm{Frob}_p\in G_{\mathbb{Q}}\) denotes an arithmetic Frobenius element at \(p\).

\bigskip \noindent\textbf{Lemma 2.9.} In Case B, let \(p\nmid m\ell\) be a prime of good reduction for \(X\) (or unramified in the splitting field \(F/\mathbb{Q}\) of \(\mathrm{NS}(X_{\overline{\mathbb{Q}}})\)). Then \[ a_p([k])= \begin{cases} \displaystyle\sum_{\tau\in G_{\mathbb{Q}}/G_{K_k}}\operatorname{Tr}\bigl(\rho_\ell(\tau^{-1}\mathrm{Frob}_p\tau)\bigm|V_{\mathrm{alg}}[\zeta_m^k]\bigr) & \text{if }p\equiv 1\pmod{d_k},\\ 0 & \text{if }p\not\equiv 1\pmod{d_k}. \end{cases} \] In particular, if \(\rho_\ell(\mathrm{Frob}_p)\) is central in the finite image \(\rho_\ell(G_{\mathbb{Q}})\), then \(a_p([k])=\varphi(d_k)\,\operatorname{Tr}\bigl(\rho_\ell(\mathrm{Frob}_p)\bigm|V_{\mathrm{alg}}[\zeta_m^k]\bigr)\) whenever \(p\equiv 1\pmod{d_k}\).

\medskip \noindent\textbf{Proof.} Since \(p\nmid m\ell\) is unramified in \(F\) and \(K_k\), the inertia subgroup \(I_p\subset G_{\mathbb{Q}}\) acts trivially on \(V_{\mathrm{alg}}\) and \(\chi(\mathrm{Frob}_p)\equiv p\pmod{d_k}\). Note that \(G_{K_k}\triangleleft G_{\mathbb{Q}}\). If \(p\not\equiv 1\pmod{d_k}\), then \(\chi(\mathrm{Frob}_p)^{-1}r\not\equiv r\pmod{m}\) for all \(r\in[k]\), so \(\rho_\ell(\mathrm{Frob}_p)\) maps each summand \(V_{\mathrm{alg}}[\zeta_m^r]\) into a distinct summand \(V_{\mathrm{alg}}[\zeta_m^{\chi(\mathrm{Frob}_p)^{-1}r}]\) and its trace vanishes. If \(p\equiv 1\pmod{d_k}\), then \(\mathrm{Frob}_p\in G_{K_k}\) preserves each summand and the induced character formula [19] applies (with all \(\varphi(d_k)\) terms equal when \(\rho_\ell(\mathrm{Frob}_p)\) is central). \textbf{Q.E.D.}

\bigskip We next define the corresponding sector and orbit \(L\)-functions and record their Euler-product identities.

\medskip \noindent\textbf{Definition 2.10.} In Case~A the sector \(L\)-function is \[ L(V_{\mathrm{alg}}[\zeta_m^k],s):=\prod_{p}\det\bigl(1-p^{-s}\rho_\ell(\mathrm{Frob}_p)\bigm|V_{\mathrm{alg}}[\zeta_m^k]^{I_p}\bigr)^{-1}, \] and in Case~B the orbit \(L\)-function \(L(V_{\mathrm{alg}}[[k]],s)\) is defined analogously on \(V_{\mathrm{alg}}[[k]]\).\par
Since \(\rho_\ell\) factors through the finite quotient \(\mathrm{Gal}(F/\mathbb{Q})\) (Lemma~3.1), the local Euler factor at every prime \(p\) (including \(p=\ell\)) is well-defined independently of \(\ell\); fixing a field isomorphism \(\overline{\mathbb{Q}}_\ell\cong\mathbb{C}\) compatible with \(\iota\) and \(\overline{\mathbb{Q}}\hookrightarrow\mathbb{C}\) views these Euler products as complex \(L\)-functions. \par
By Proposition~2.6 and the induction invariance of Artin \(L\)-functions [17], one has the exact identity of Euler products \[ L(V_{\mathrm{alg}}[[k]],s)=L_{K_k}(V_{\mathrm{alg}}[\zeta_m^k],s). \]\par
More precisely, for every prime \(p\) the local Euler factors satisfy \[ \det\bigl(1-p^{-s}\rho_\ell(\mathrm{Frob}_p)\bigm|V_{\mathrm{alg}}[[k]]^{I_p}\bigr) =\prod_{v\mid p}\det\bigl(1-(\mathrm{N}_{K_k/\mathbb{Q}}v)^{-s}\rho_\ell(\mathrm{Frob}_v)\bigm|V_{\mathrm{alg}}[\zeta_m^k]^{I_v}\bigr), \] where \(v\) runs over the places of \(K_k\) above \(p\) and \(I_v\subset G_{K_k}\) denotes the inertia group at \(v\). Pairwise orthogonality of the projectors and multiplicativity of determinants over direct sums yield the global factorisations \[ L(V_{\mathrm{alg}},s)=\prod_{k\in\mathbb{Z}/m\mathbb{Z}} L(V_{\mathrm{alg}}[\zeta_m^k],s)\quad\text{(Case A)}, \qquad L(V_{\mathrm{alg}},s)=\prod_{[k]}L(V_{\mathrm{alg}}[[k]],s)\quad\text{(Case B)}. \]

\bigskip Finally we record the dimensions of the Galois-invariant subspaces.

\medskip \noindent\textbf{Definition 2.11.} Set \[ r_{\mathrm{alg}}(k):=\dim_{\overline{\mathbb{Q}}_\ell}V_{\mathrm{alg}}[\zeta_m^k]^{G_{\mathbb{Q}}}\quad\text{(Case A)}, \qquad r_{\mathrm{alg}}([k]):=\dim_{\overline{\mathbb{Q}}_\ell}V_{\mathrm{alg}}[[k]]^{G_{\mathbb{Q}}}\quad\text{(Case B)}. \] For the trivial orbit \([0]=\{0\}\) we have \(V_{\mathrm{alg}}[[0]]=V_{\mathrm{alg}}[\zeta_m^0]\), and we write \(r_{\mathrm{alg}}(0)\) interchangeably with \(r_{\mathrm{alg}}([0])\). In Case~B, Frobenius reciprocity applied to the induced representation of Proposition~2.6 gives \begin{equation} r_{\mathrm{alg}}([k])=\dim_{\overline{\mathbb{Q}}_\ell}V_{\mathrm{alg}}[\zeta_m^k]^{G_{K_k}}\le\dim_{\overline{\mathbb{Q}}_\ell}V_{\mathrm{alg}}[\zeta_m^k]=\frac1{\varphi(d_k)}\dim_{\overline{\mathbb{Q}}_\ell}V_{\mathrm{alg}}[[k]]. \tag{2.1} \end{equation} In both cases the total \(G_{\mathbb{Q}}\)-invariant dimension decomposes additively across the sectors (respectively orbit sectors). 

\section{Galois Image and Artin $L$-Functions}

\subsection{Finiteness of the Galois Image on the N\'eron--Severi Group}

The starting point for the arithmetic analysis of \(V_{\mathrm{alg}}\) is the discreteness of the N\'eron--Severi lattice, which forces the Galois action to factor through a finite quotient.

\bigskip \noindent\textbf{Lemma 3.1.} Let \(X/\mathbb{Q}\) be a smooth projective variety. The Galois representations \[ \rho_{\mathrm{NS}}\colon G_{\mathbb{Q}}\to\mathrm{Aut}(\mathrm{NS}(X_{\overline{\mathbb{Q}}})),\qquad \rho_\ell\colon G_{\mathbb{Q}}\to\mathrm{Aut}(V_{\mathrm{alg}}) \] factor through a common finite Galois quotient \(\mathrm{Gal}(F/\mathbb{Q})\). In particular, the inertia subgroup \(I_p\subset G_{\mathbb{Q}}\) acts trivially on \(V_{\mathrm{alg}}\) for every prime \(p\nmid\operatorname{disc}(F/\mathbb{Q})\).

\medskip \noindent\textbf{Proof.} By the theorem of the base, \(\mathrm{NS}(X_{\overline{\mathbb{Q}}})=\mathrm{Pic}(X_{\overline{\mathbb{Q}}})/\mathrm{Pic}^0(X_{\overline{\mathbb{Q}}})\) modulo torsion is a free \(\mathbb{Z}\)-module of finite rank \(\rho(X_{\overline{\mathbb{Q}}})\), so its basis classes are represented by divisors defined over some finite Galois extension \(E/\mathbb{Q}\). Then \(G_E=\mathrm{Gal}(\overline{\mathbb{Q}}/E)\) acts trivially on \(\mathrm{NS}(X_{\overline{\mathbb{Q}}})\). Since \(c_1\) is \(G_{\mathbb{Q}}\)-equivariant and injective on \(\mathrm{NS}(X_{\overline{\mathbb{Q}}})\otimes_{\mathbb{Z}}\overline{\mathbb{Q}}_\ell\), we have \(\ker\rho_{\mathrm{NS}}=\ker\rho_\ell\supset G_E\), so their common fixed field \(F:=\overline{\mathbb{Q}}^{\ker\rho_{\mathrm{NS}}}\subset E\) (the Galois splitting field of \(\mathrm{NS}(X_{\overline{\mathbb{Q}}})\)) is a finite Galois extension of \(\mathbb{Q}\) [17, 25]. Thus \(\rho_{\mathrm{NS}}\) and \(\rho_\ell\) factor through \(\mathrm{Gal}(F/\mathbb{Q})\), and \(I_p\subset G_F\) acts trivially on \(V_{\mathrm{alg}}\) for all \(p\nmid\operatorname{disc}(F/\mathbb{Q})\). \textbf{Q.E.D.}

\bigskip This finiteness extends immediately to the symmetry sectors of Section~2.

\medskip \noindent\textbf{Corollary 3.2.} The global \(L\)-function \(L(V_{\mathrm{alg}},s)\) is an Artin \(L\)-function over \(\mathbb{Q}\). Moreover: \begin{enumerate} \item[\textup{(1)}] In Case~A, \(L(V_{\mathrm{alg}}[\zeta_m^k],s)\) is an Artin \(L\)-function over \(\mathbb{Q}\) for each \(k\in\mathbb{Z}/m\mathbb{Z}\). \item[\textup{(2)}] In Case~B, \(L(V_{\mathrm{alg}}[[k]],s)\) is an Artin \(L\)-function over \(\mathbb{Q}\) for each Galois orbit \([k]\subset\mathbb{Z}/m\mathbb{Z}\). \end{enumerate}

\medskip \noindent\textbf{Proof.} By Lemma~3.1, \(\rho_\ell\) factors through the finite quotient \(\mathrm{Gal}(F/\mathbb{Q})\). By Lemma~2.4(1) and Lemma~2.5, the projectors \(P_k\) (in Case~A) and \(P_{[k]}\) (in Case~B) commute with \(\rho_\ell(G_{\mathbb{Q}})\), so their images \(V_{\mathrm{alg}}[\zeta_m^k]\) and \(V_{\mathrm{alg}}[[k]]\) are \(G_{\mathbb{Q}}\)-subrepresentations factoring through the same finite quotient [17, 19]. \textbf{Q.E.D.}

\subsection{Classical Pole Order Formula and Additive Refinement}

We recall the classical relation between the pole order of an Artin \(L\)-function at \(s=1\) and the multiplicity of the trivial representation, and combine it with the induced structure of Section~2.2 to derive sector-wise and global pole-order bounds.

\bigskip \noindent\textbf{Lemma 3.3.} Let \(V\) be a finite-dimensional \(\overline{\mathbb{Q}}_\ell\)-vector space equipped with a continuous representation \(\varrho\colon G_{\mathbb{Q}}\to\mathrm{Aut}(V)\) with finite image. The associated Artin \(L\)-function \[ L(V,s)=\prod_{p}\det\bigl(1-p^{-s}\varrho(\mathrm{Frob}_p)\bigm|V^{I_p}\bigr)^{-1} \] has a pole at \(s=1\) of order \[ \mathrm{ord}_{s=1}L(V,s)=\dim_{\overline{\mathbb{Q}}_\ell}V^{G_{\mathbb{Q}}}. \]

\medskip \noindent\textbf{Proof.} Since \(\varrho\) has finite image, Maschke's theorem yields a \(G_{\mathbb{Q}}\)-equivariant decomposition \(V=V^{G_{\mathbb{Q}}}\oplus V^{\mathrm{non}}\) into trivial and non-trivial irreducible summands [19]. Multiplicativity of Artin \(L\)-functions over direct sums gives \[ L(V,s)=\zeta(s)^{\dim_{\overline{\mathbb{Q}}_\ell}V^{G_{\mathbb{Q}}}}\,L(V^{\mathrm{non}},s). \] The Riemann zeta function \(\zeta(s)\) has a simple pole at \(s=1\), whereas the \(L\)-function of every non-trivial irreducible Artin representation is holomorphic and non-vanishing at \(s=1\) by Brauer's induction theorem and the non-vanishing of abelian \(L\)-functions at \(s=1\) [17]. \textbf{Q.E.D.}

\bigskip Applying Lemma~3.3 to the sector and orbit subrepresentations yields the sector-wise pole formula and its totient suppression in Case~B.

\medskip \noindent\textbf{Proposition 3.4.} In Case~A, for each \(k\in\mathbb{Z}/m\mathbb{Z}\) one has \[ \mathrm{ord}_{s=1}L(V_{\mathrm{alg}}[\zeta_m^k],s)=r_{\mathrm{alg}}(k)=\dim_{\overline{\mathbb{Q}}_\ell}V_{\mathrm{alg}}[\zeta_m^k]^{G_{\mathbb{Q}}}. \] In Case~B, for each Galois orbit \([k]\subset\mathbb{Z}/m\mathbb{Z}\) with \(d_k=m/\gcd(m,k)\) and \(K_k=\mathbb{Q}(\zeta_{d_k})\), one has \[ \mathrm{ord}_{s=1}L(V_{\mathrm{alg}}[[k]],s)=\mathrm{ord}_{s=1}L_{K_k}(V_{\mathrm{alg}}[\zeta_m^k],s)=r_{\mathrm{alg}}([k])\le\frac1{\varphi(d_k)}\dim_{\overline{\mathbb{Q}}_\ell}V_{\mathrm{alg}}[[k]], \] where equality holds in the upper bound if and only if \(G_{K_k}\) acts trivially on \(V_{\mathrm{alg}}[\zeta_m^k]\). In particular, whenever \(d_k>2\) and \(V_{\mathrm{alg}}[[k]]\neq 0\), at least a fraction \(1-1/\varphi(d_k)\ge 1/2\) of the dimension of \(V_{\mathrm{alg}}[[k]]\) splits into non-trivial irreducible \(G_{\mathbb{Q}}\)-summands whose \(L\)-functions are holomorphic and non-vanishing at \(s=1\).

\medskip \noindent\textbf{Proof.} The pole-order equalities follow from Corollary~3.2, Lemma~3.3, and Definition~2.10. In Case~B, (2.1) yields \(r_{\mathrm{alg}}([k])=\dim_{\overline{\mathbb{Q}}_\ell}V_{\mathrm{alg}}[\zeta_m^k]^{G_{K_k}}\le\frac{1}{\varphi(d_k)}\dim_{\overline{\mathbb{Q}}_\ell}V_{\mathrm{alg}}[[k]]\), with equality if and only if \(G_{K_k}\) acts trivially on \(V_{\mathrm{alg}}[\zeta_m^k]\). For \(d_k>2\), one has \(\varphi(d_k)\ge 2\), and the complementary \(G_{\mathbb{Q}}\)-subrepresentation of dimension at least \((1-1/\varphi(d_k))\dim_{\overline{\mathbb{Q}}_\ell}V_{\mathrm{alg}}[[k]]\) contributes only holomorphic non-vanishing factors at \(s=1\) by Lemma~3.3. \textbf{Q.E.D.}

\bigskip The global pole order is the sum of the sector contributions.

\medskip \noindent\textbf{Corollary 3.5.} The global \(L\)-function \(L(V_{\mathrm{alg}},s)\) has pole order \(\mathrm{ord}_{s=1}L(V_{\mathrm{alg}},s)=\dim_{\overline{\mathbb{Q}}_\ell}V_{\mathrm{alg}}^{G_{\mathbb{Q}}}\) given by \[ \mathrm{ord}_{s=1}L(V_{\mathrm{alg}},s)=\sum_{k\in\mathbb{Z}/m\mathbb{Z}}r_{\mathrm{alg}}(k)\quad\text{(Case~A)}, \qquad \mathrm{ord}_{s=1}L(V_{\mathrm{alg}},s)=\sum_{[k]}r_{\mathrm{alg}}([k])\quad\text{(Case~B)}. \]\par
Moreover, in Case~B the global pole order is bounded above by \begin{equation} \mathrm{ord}_{s=1}L(V_{\mathrm{alg}},s)\le\sum_{[k]}\frac1{\varphi(d_k)}\dim_{\overline{\mathbb{Q}}_\ell}V_{\mathrm{alg}}[[k]], \tag{3.1} \end{equation} and if \(\mathbb{Q}(\zeta_{d_k})\not\subset F\) for a given orbit \([k]\), then \(r_{\mathrm{alg}}([k])=0\).

\medskip \noindent\textbf{Proof.} Taking \(\mathrm{ord}_{s=1}\) across the factorisations in Definition~2.10 and applying Proposition~3.4 yields the additive identities and (3.1). The vanishing \(r_{\mathrm{alg}}([k])=0\) whenever \(\mathbb{Q}(\zeta_{d_k})\not\subset F\) follows from Corollary~2.7. \textbf{Q.E.D.}

\bigskip We illustrate the constraints on an order-\(3\) generalised Kummer fourfold.

\medskip \noindent\textbf{Example 3.6.} Let \(X/\mathbb{Q}\) be a hyperk\"ahler fourfold of generalised Kummer type (\(b_2(X)=7\)) equipped with a faithful non-symplectic automorphism \(\psi\) of order \(m=3\) defined over \(K=\mathbb{Q}(\zeta_3)=\mathbb{Q}(\sqrt{-3})\) (Case~B). Then \(\operatorname{Im}(\chi)=(\mathbb{Z}/3\mathbb{Z})^\times\) has a single non-trivial orbit \([1]=\{1,2\}\), with \(d_1=3\) and \(K_1=K\). By the classification of such automorphisms [5, 16], the invariant lattice \(H^2(X,\mathbb{Z})^\psi\) (of rank \(r_0\in\{1,3,5\}\)) is contained in \(\mathrm{NS}(X_{\overline{\mathbb{Q}}})\), while the non-trivial orbit sector \(V_{\mathrm{alg}}[[1]]\) has dimension equal to the Picard rank jump \(\Delta_\psi=\rho(X_{\overline{\mathbb{Q}}})-r_0\), which is divisible by \(\varphi(3)=2\).

\begin{enumerate} \item[\textup{(i)}] \textbf{Splitting-field obstruction.} If the Galois splitting field \(F/\mathbb{Q}\) of \(\mathrm{NS}(X_{\overline{\mathbb{Q}}})\) does not contain \(\mathbb{Q}(\zeta_3)\) (for instance if \(F\) is totally real, or \([F:\mathbb{Q}]\) is odd), then Corollary~2.7 forces \(V_{\mathrm{alg}}[[1]]=0\), hence \(\Delta_\psi=0\). In this case the pole of \(L(V_{\mathrm{alg}},s)\) at \(s=1\) is concentrated entirely in the trivial sector: \[ \mathrm{ord}_{s=1}L(V_{\mathrm{alg}},s)=r_{\mathrm{alg}}(0)\le r_0. \]

\item[\textup{(ii)}] \textbf{Minimal non-zero jump \(\Delta_\psi=2\) and explicit traces.} Consider a special rational fibre with minimal non-zero jump \(\Delta_\psi=2\), for which the excess divisor classes in \(V_{\mathrm{alg}}[[1]]\) are defined over \(K=\mathbb{Q}(\zeta_3)\) (so that \(G_K\) acts trivially on the one-dimensional sectors \(V_{\mathrm{alg}}[\zeta_3^1]\) and \(V_{\mathrm{alg}}[\zeta_3^2]\); explicit \(\mathbb{Q}\)-models realising this situation are constructed in Section~5.5). By Proposition~2.6 the two-dimensional orbit sector is the induced representation \[ V_{\mathrm{alg}}[[1]]\cong\operatorname{Ind}_{G_K}^{G_{\mathbb{Q}}}(\mathbf{1})\cong\mathbf{1}\oplus\chi_{-3}, \] where \(\chi_{-3}=\bigl(\frac{-3}{\cdot}\bigr)\) is the primitive quadratic Dirichlet character associated with \(\mathbb{Q}(\sqrt{-3})\). The corresponding orbit Artin \(L\)-function is therefore \[ L(V_{\mathrm{alg}}[[1]],s)=\zeta_K(s)=\zeta(s)L(s,\chi_{-3}). \] Since \(L(1,\chi_{-3})=\pi/(3\sqrt{3})\neq 0\), the non-trivial orbit of dimension \(\Delta_\psi=2\) contributes only \(r_{\mathrm{alg}}([1])=1\) to the pole at \(s=1\), in agreement with the totient bound \(r_{\mathrm{alg}}([1])\le\Delta_\psi/\varphi(3)=1\). Exactly half the dimension falls into the holomorphic non-vanishing factor \(L(s,\chi_{-3})\).\par
For any prime \(p\nmid 3\ell\) of good reduction, the arithmetic-progression trace law of Lemma~2.9 is visible by hand: \begin{itemize} \item if \(p\equiv 2\pmod{3}\), then \(\chi_{-3}(p)=-1\) and \(\mathrm{Frob}_p\) swaps the two cyclotomic sectors \(V_{\mathrm{alg}}[\zeta_3^1]\) and \(V_{\mathrm{alg}}[\zeta_3^2]\), so the orbit trace vanishes: \(a_p([1])=1+\chi_{-3}(p)=0\); \item if \(p\equiv 1\pmod{3}\), then \(\chi_{-3}(p)=+1\) and \(a_p([1])=1+\chi_{-3}(p)=2=\varphi(3)\cdot\dim_{\overline{\mathbb{Q}}_\ell}V_{\mathrm{alg}}[\zeta_3^1]\). \end{itemize} \end{enumerate} 

\section{Grid Refinement}

\subsection{Double Decomposition with Additional Automorphisms}

Let \(X/\mathbb{Q}\) be a smooth projective variety equipped with the cyclic action of \(\mu_m=\langle\psi\rangle\) as in Definition~2.1. Throughout this section we assume that \(G\subset\mathrm{Aut}(X_{\mathbb{Q}})\) is a finite subgroup defined over \(\mathbb{Q}\) that acts faithfully on \(X\) and commutes with \(\mu_m\). To obtain a left action of the (possibly non-abelian) group \(G\) on cohomology, we let each \(g\in G\) act on \(H^2(X_{\overline{\mathbb{Q}}},\overline{\mathbb{Q}}_\ell(1))\) (and hence on \(V_{\mathrm{alg}}\)) via the inverse pullback \((g^{-1})^*\), and still denote this linear operator by \(g\); it commutes with both \(\psi\) and \(G_{\mathbb{Q}}\).\par
The cyclotomic projectors may be refined by the central idempotents of \(G\).

\bigskip \noindent\textbf{Definition 4.1.} Let \(\widehat{G}\) denote the set of isomorphism classes of irreducible representations of \(G\) over \(\overline{\mathbb{Q}}_\ell\). For each \(\rho\in\widehat{G}\) of degree \(\dim\rho\) and character \(\chi_\rho\), the associated central idempotent in \(\overline{\mathbb{Q}}_\ell[G]\) is \[ Q_\rho:=\frac{\dim\rho}{|G|}\sum_{g\in G}\chi_\rho(g^{-1})g, \] where \(g\) also denotes the induced operator on \(V_{\mathrm{alg}}\). The projectors \(\{Q_\rho\}_{\rho\in\widehat{G}}\) are pairwise orthogonal idempotents summing to the identity on \(V_{\mathrm{alg}}\) [19]. Combining them with the cyclotomic projectors \(\{P_k\}_{k\in\mathbb{Z}/m\mathbb{Z}}\) yields the orthogonal grid decomposition \[ V_{\mathrm{alg}}=\bigoplus_{k\in\mathbb{Z}/m\mathbb{Z}}\bigoplus_{\rho\in\widehat{G}}V_{\mathrm{alg}}[\zeta_m^k,\rho],\qquad V_{\mathrm{alg}}[\zeta_m^k,\rho]:=P_k Q_\rho\,V_{\mathrm{alg}}. \]

\medskip The orthogonality of the products \(\{P_k Q_\rho\}\) in Definition~4.1 is algebraic. If in addition \(V_{\mathrm{alg}}\) carries a non-degenerate symmetric bilinear form preserved by \(G\times\mu_m\) (for instance the Beauville--Bogomolov--Fujiki form [3]), then denoting by \(T^\dagger\) the adjoint of an operator \(T\) with respect to this form, the relations \(\psi^\dagger=\psi^{-1}\), \(g^\dagger=g^{-1}\), and \(\chi_\rho(g)=\chi_{\rho^\vee}(g^{-1})\) yield \((P_k Q_\rho)^\dagger=P_{-k}Q_{\rho^\vee}\), so \(V_{\mathrm{alg}}[\zeta_m^k,\rho]\) pairs non-degenerately only with the dual summand \(V_{\mathrm{alg}}[\zeta_m^{-k},\rho^\vee]\) and is orthogonal to all other grid summands (cf.\ Remark~2.3).

\bigskip \noindent\textbf{Lemma 4.2.} For every \(k\in\mathbb{Z}/m\mathbb{Z}\) and \(\rho\in\widehat{G}\), the projectors \(P_k\) and \(Q_\rho\) commute, and \(\rho_\ell(\sigma)Q_\rho\rho_\ell(\sigma)^{-1}=Q_\rho\) for all \(\sigma\in G_{\mathbb{Q}}\). Consequently: \begin{enumerate} \item[\textup{(1)}] In Case~A, each grid summand \(V_{\mathrm{alg}}[\zeta_m^k,\rho]\) is a \(G_{\mathbb{Q}}\)-subrepresentation. \item[\textup{(2)}] In Case~B, the combined orbit projector \(P_{[k]}Q_\rho=\bigl(\sum_{r\in[k]}P_r\bigr)Q_\rho\) commutes with \(\rho_\ell(G_{\mathbb{Q}})\), and the corresponding orbit grid summand \[ V_{\mathrm{alg}}[[k],\rho]:=P_{[k]}Q_\rho\,V_{\mathrm{alg}}=\bigoplus_{r\in[k]}V_{\mathrm{alg}}[\zeta_m^r,\rho] \] is a \(G_{\mathbb{Q}}\)-subrepresentation. \end{enumerate}

\medskip \noindent\textbf{Proof.} Since \(G\subset\mathrm{Aut}(X_{\mathbb{Q}})\) commutes with \(\mu_m\) and \(G_{\mathbb{Q}}\), and \(\rho_\ell(\sigma)\) is \(\overline{\mathbb{Q}}_\ell\)-linear (fixing the scalars \(\chi_\rho(g^{-1})\in\overline{\mathbb{Q}}_\ell\)), \(Q_\rho\) commutes with both \(P_k\) and \(\rho_\ell(G_{\mathbb{Q}})\). Claims (1) and (2) then follow from Lemma~2.4(1) and Lemma~2.5. \textbf{Q.E.D.}

\bigskip The grid decomposition yields a corresponding factorisation of Artin \(L\)-functions.

\medskip \noindent\textbf{Proposition 4.3.} Define the grid \(L\)-functions \(L(V_{\mathrm{alg}}[\zeta_m^k,\rho],s)\) in Case~A and \(L(V_{\mathrm{alg}}[[k],\rho],s)\) in Case~B via local Euler factors as in Definition~2.10. Then each factor is an Artin \(L\)-function over \(\mathbb{Q}\), and the global \(L\)-function factors as \[ L(V_{\mathrm{alg}},s)=\prod_{k\in\mathbb{Z}/m\mathbb{Z}}\prod_{\rho\in\widehat{G}}L(V_{\mathrm{alg}}[\zeta_m^k,\rho],s)\quad\text{(Case~A)}, \qquad L(V_{\mathrm{alg}},s)=\prod_{[k]}\prod_{\rho\in\widehat{G}}L(V_{\mathrm{alg}}[[k],\rho],s)\quad\text{(Case~B)}. \]

\medskip \noindent\textbf{Proof.} By Lemma~4.2, \(\{P_k Q_\rho\}_{k,\rho}\) (Case~A) and \(\{P_{[k]}Q_\rho\}_{[k],\rho}\) (Case~B) form complete systems of pairwise orthogonal \(G_{\mathbb{Q}}\)-equivariant idempotents. Their images factor through the finite Galois quotient of Lemma~3.1, and multiplicativity of determinants over direct sums yields the Artin \(L\)-function factorisations. \textbf{Q.E.D.}

\subsection{Schur Multiplicity, Pole Quantisation, and Additive Refinement}

For a general (possibly non-abelian) finite group \(G\), the grid summands carry a Schur multiplicity structure.

\bigskip \noindent\textbf{Proposition 4.4.} For each \(k\in\mathbb{Z}/m\mathbb{Z}\) and \(\rho\in\widehat{G}\) realised on a \(\overline{\mathbb{Q}}_\ell\)-vector space \(W_\rho\) of dimension \(\dim\rho\), define the multiplicity space \[ M_{k,\rho}:=\operatorname{Hom}_G\bigl(W_\rho,V_{\mathrm{alg}}[\zeta_m^k]\bigr). \] Post-composition with \(\rho_\ell(\sigma)\) endows \(M_{k,\rho}\) with a continuous action of \(G_{\mathbb{Q}}\) in Case~A (and of \(G_{K_k}\) in Case~B, where \(K_k=\mathbb{Q}(\zeta_{d_k})\)). Equipping \(W_\rho\) with the trivial Galois action, the evaluation map \[ \mathrm{ev}_{k,\rho}\colon W_\rho\otimes_{\overline{\mathbb{Q}}_\ell}M_{k,\rho}\longrightarrow V_{\mathrm{alg}}[\zeta_m^k,\rho],\qquad w\otimes f\longmapsto f(w) \] yields canonical isomorphisms \begin{align*} V_{\mathrm{alg}}[\zeta_m^k,\rho]&\cong W_\rho\boxtimes M_{k,\rho}&&\text{as }(G\times G_{\mathbb{Q}})\text{-representations (Case~A)},\\ V_{\mathrm{alg}}[\zeta_m^k,\rho]&\cong W_\rho\boxtimes M_{k,\rho}&&\text{as }(G\times G_{K_k})\text{-representations (Case~B)},\\ V_{\mathrm{alg}}[[k],\rho]&\cong\operatorname{Ind}_{G_{K_k}}^{G_{\mathbb{Q}}}\bigl(V_{\mathrm{alg}}[\zeta_m^k,\rho]\bigr)\cong W_\rho\boxtimes\operatorname{Ind}_{G_{K_k}}^{G_{\mathbb{Q}}}(M_{k,\rho})&&\text{as }(G\times G_{\mathbb{Q}})\text{-representations (Case~B)}. \end{align*} Consequently, the grid Artin \(L\)-functions over \(\mathbb{Q}\) are exact \((\dim\rho)\)-th powers: \[ L(V_{\mathrm{alg}}[\zeta_m^k,\rho],s)=L(M_{k,\rho},s)^{\dim\rho}\quad\text{(Case~A)}, \qquad L(V_{\mathrm{alg}}[[k],\rho],s)=L_{K_k}(M_{k,\rho},s)^{\dim\rho}\quad\text{(Case~B)}. \] Here \(\boxtimes\) denotes the external tensor product (with \(G\) acting on the first factor and the Galois group on the second).

\medskip \noindent\textbf{Proof.} By Schur's lemma, \(\mathrm{ev}_{k,\rho}\) is a \(G\)-equivariant linear isomorphism onto \(V_{\mathrm{alg}}[\zeta_m^k,\rho]\); since \(\rho_\ell(\sigma)\) commutes with \(G\), the action \((\sigma\cdot f)(w):=\rho_\ell(\sigma)(f(w))\) makes \(\mathrm{ev}_{k,\rho}\) a \((G\times G_{\mathbb{Q}})\)-isomorphism in Case~A and a \((G\times G_{K_k})\)-isomorphism in Case~B. In Case~B, since \(G\) commutes with \(G_{\mathbb{Q}}\) and \(\mu_m\), the canonical isomorphism of Proposition~2.6 is \((G\times G_{\mathbb{Q}})\)-equivariant; applying \(Q_\rho\) with trivial \(G_{\mathbb{Q}}\)-action on \(W_\rho\) therefore yields \(V_{\mathrm{alg}}[[k],\rho]\cong\operatorname{Ind}_{G_{K_k}}^{G_{\mathbb{Q}}}(W_\rho\boxtimes M_{k,\rho})\cong W_\rho\boxtimes\operatorname{Ind}_{G_{K_k}}^{G_{\mathbb{Q}}}(M_{k,\rho})\). Viewing these spaces solely as \(G_{\mathbb{Q}}\)-representations (so that \(W_\rho\boxtimes U\cong U^{\oplus\dim\rho}\)), multiplicativity of \(L\)-functions over direct sums and induction invariance [17] yield the stated \((\dim\rho)\)-th power identities. \textbf{Q.E.D.}

\bigskip The multiplicity structure quantises the pole orders on each grid summand.

\medskip \noindent\textbf{Proposition 4.5.} In Case~A, for each pair \((k,\rho)\in(\mathbb{Z}/m\mathbb{Z})\times\widehat{G}\), let \(r_{\mathrm{alg}}(k,\rho):=\dim_{\overline{\mathbb{Q}}_\ell}V_{\mathrm{alg}}[\zeta_m^k,\rho]^{G_{\mathbb{Q}}}\). Then \[ \mathrm{ord}_{s=1}L(V_{\mathrm{alg}}[\zeta_m^k,\rho],s)=r_{\mathrm{alg}}(k,\rho)=(\dim\rho)\cdot\dim_{\overline{\mathbb{Q}}_\ell}M_{k,\rho}^{G_{\mathbb{Q}}}\in(\dim\rho)\,\mathbb{Z}_{\ge 0}. \] In Case~B, for each pair \(([k],\rho)\), let \(r_{\mathrm{alg}}([k],\rho):=\dim_{\overline{\mathbb{Q}}_\ell}V_{\mathrm{alg}}[[k],\rho]^{G_{\mathbb{Q}}}\). Then \[ \mathrm{ord}_{s=1}L(V_{\mathrm{alg}}[[k],\rho],s)=r_{\mathrm{alg}}([k],\rho)=(\dim\rho)\cdot\dim_{\overline{\mathbb{Q}}_\ell}M_{k,\rho}^{G_{K_k}}\in(\dim\rho)\,\mathbb{Z}_{\ge 0}, \] and \(r_{\mathrm{alg}}([k],\rho)\le\frac{1}{\varphi(d_k)}\dim_{\overline{\mathbb{Q}}_\ell}V_{\mathrm{alg}}[[k],\rho]\).

\medskip \noindent\textbf{Proof.} Taking \(G_{\mathbb{Q}}\)-invariants in Proposition~4.4 (via Frobenius reciprocity in Case~B) gives \(V_{\mathrm{alg}}[\zeta_m^k,\rho]^{G_{\mathbb{Q}}}\cong W_\rho\otimes_{\overline{\mathbb{Q}}_\ell}M_{k,\rho}^{G_{\mathbb{Q}}}\) and \(V_{\mathrm{alg}}[[k],\rho]^{G_{\mathbb{Q}}}\cong W_\rho\otimes_{\overline{\mathbb{Q}}_\ell}M_{k,\rho}^{G_{K_k}}\); the statements then follow from Proposition~4.3, Lemma~3.3, and the dimension relation \(\dim_{\overline{\mathbb{Q}}_\ell}V_{\mathrm{alg}}[[k],\rho]=\varphi(d_k)(\dim\rho)\dim_{\overline{\mathbb{Q}}_\ell}M_{k,\rho}\) of Proposition~4.4 (cf.~(2.1)). \textbf{Q.E.D.}

\bigskip Combining the cell-wise grid formulae of Propositions~4.4--4.5 with the global factorisation and splitting-field obstruction yields the main structural theorem of Sections~2--4.

\medskip \noindent\textbf{Theorem 4.6.} Let \(X/\mathbb{Q}\) be a smooth projective variety equipped with a faithful cyclic action of \(\mu_m=\langle\psi\rangle\) as in Definition~2.1 and a commuting finite subgroup \(G\subset\mathrm{Aut}(X_{\mathbb{Q}})\) as in Definition~4.1. \begin{enumerate} \item[\textup{(1)}] In Case~A, the global pole order at \(s=1\) satisfies \[ \mathrm{ord}_{s=1}L(V_{\mathrm{alg}},s)=\dim_{\overline{\mathbb{Q}}_\ell}V_{\mathrm{alg}}^{G_{\mathbb{Q}}}=\sum_{k\in\mathbb{Z}/m\mathbb{Z}}r_{\mathrm{alg}}(k)=\sum_{k\in\mathbb{Z}/m\mathbb{Z}}\sum_{\rho\in\widehat{G}}r_{\mathrm{alg}}(k,\rho), \] where each grid contribution \(r_{\mathrm{alg}}(k,\rho)\) is a non-negative integer multiple of \(\dim\rho\).

\item[\textup{(2)}] In Case~B, let \([k]\subset\mathbb{Z}/m\mathbb{Z}\) run over the orbits of \(\operatorname{Im}(\chi)\), with \(d_k=m/\gcd(m,k)\) and \(K_k=\mathbb{Q}(\zeta_{d_k})\). The global pole order at \(s=1\) satisfies \[ \mathrm{ord}_{s=1}L(V_{\mathrm{alg}},s)=\dim_{\overline{\mathbb{Q}}_\ell}V_{\mathrm{alg}}^{G_{\mathbb{Q}}}=\sum_{[k]}r_{\mathrm{alg}}([k])=\sum_{[k]}\sum_{\rho\in\widehat{G}}r_{\mathrm{alg}}([k],\rho), \] where each grid contribution satisfies \[ r_{\mathrm{alg}}([k],\rho)=(\dim\rho)\cdot\dim_{\overline{\mathbb{Q}}_\ell}M_{k,\rho}^{G_{K_k}}\le\frac1{\varphi(d_k)}\dim_{\overline{\mathbb{Q}}_\ell}V_{\mathrm{alg}}[[k],\rho]. \]\par
Furthermore, if the Galois splitting field \(F/\mathbb{Q}\) of \(\mathrm{NS}(X_{\overline{\mathbb{Q}}})\) does not contain \(\mathbb{Q}(\zeta_{d_k})\), then \(V_{\mathrm{alg}}[[k]]=0\) and \(r_{\mathrm{alg}}([k])=r_{\mathrm{alg}}([k],\rho)=0\) for all \(\rho\in\widehat{G}\). \end{enumerate}

\medskip \noindent\textbf{Proof.} Taking \(\mathrm{ord}_{s=1}\) in the factorisation of Proposition~4.3 and applying Proposition~4.5 alongside Corollary~3.5 shows that the global pole order equals \(\dim_{\overline{\mathbb{Q}}_\ell}V_{\mathrm{alg}}^{G_{\mathbb{Q}}}\) and splits additively over both the sectors and the grid summands. Proposition~4.5 further supplies the quantisation of each grid contribution in multiples of \(\dim\rho\) together with the totient bound in Case~B. Finally, if \(\mathbb{Q}(\zeta_{d_k})\not\subset F\), then Corollary~2.7 yields \(V_{\mathrm{alg}}[[k]]=0\), whence \(V_{\mathrm{alg}}[[k],\rho]=Q_\rho V_{\mathrm{alg}}[[k]]=0\) and \(r_{\mathrm{alg}}([k])=r_{\mathrm{alg}}([k],\rho)=0\) for all \(\rho\in\widehat{G}\). \textbf{Q.E.D.} 

\section{Main Results and Applications}

\subsection{Application to Hyperk\"ahler Varieties of Generalised Kummer Type}

We first treat the case of odd prime order; the general composite-order case is developed in Section~5.3. \par Hyperk\"ahler fourfolds of generalised Kummer deformation type provide a natural setting in which the cyclotomic decomposition interacts non-trivially with the Hodge structure of \(H^2\). Let \(X/\mathbb{Q}\) be a hyperk\"ahler fourfold of generalised Kummer deformation type (i.e., deformation equivalent to \(\mathrm{Kum}_2(A)\) for an abelian surface \(A\)), so that \(b_2(X)=7\) and the Beauville--Bogomolov--Fujiki form identifies \(H^2(X,\mathbb{Z})\) with the lattice \(U^{\oplus 3}\oplus\langle-6\rangle\) [3, 16]. Suppose that \(X\) admits a faithful non-symplectic automorphism \(\psi\) of prime order \(m\ge 3\) defined over \(K=\mathbb{Q}(\zeta_m)\) as in Case~B of Definition~2.1 (see [5, 16] for the classification of such automorphisms). \par Since \(H^0(X_{\mathbb{Q}},\Omega^2_{X/\mathbb{Q}})\) is a one-dimensional \(\mathbb{Q}\)-vector space and \(\psi\) acts on \(H^{2,0}(X)\) by a primitive \(m\)-th root of unity \(\zeta_m\notin\mathbb{Q}\) for \(m\ge 3\), \(\psi\) cannot be defined over \(\mathbb{Q}\) (otherwise its eigenvalue on the one-dimensional \(\mathbb{Q}\)-space \(H^0(X_{\mathbb{Q}},\Omega^2_{X/\mathbb{Q}})\) would lie in \(\mathbb{Q}\)). Non-symplecticity therefore excludes Case~A. We work throughout under the Case~B assumption that \(\psi\) is defined over \(K=\mathbb{Q}(\zeta_m)\) and satisfies the conjugation law of Definition~2.1. (A finer analysis of the possible Galois images and unconditional holomorphy appears in Section~5.4.) \par
Let \(T(X):=\mathrm{NS}(X_{\overline{\mathbb{Q}}})^\perp\subset H^2(X,\mathbb{Z})\) denote the transcendental lattice. Because \(\psi\) acts on \(H^{2,0}(X)\) by multiplication by \(\zeta_m\neq 1\) (and on \(H^{0,2}(X)\) by \(\zeta_m^{-1}\neq 1\)), the complexification of the fixed subspace \((T(X)^\psi)_{\mathbb{C}}\) projects to zero on \(H^{2,0}(X)\oplus H^{0,2}(X)\) and therefore lies in \(H^{1,1}(X)\). By the Lefschetz \((1,1)\)-theorem [26] and the non-degeneracy of the Beauville--Bogomolov--Fujiki form on \(\mathrm{NS}(X_{\overline{\mathbb{Q}}})\) for projective \(X\) [3, 16], one obtains \(T(X)^\psi\subset\mathrm{NS}(X_{\overline{\mathbb{Q}}})\cap T(X)=\{0\}\). Consequently the invariant lattice \(H^2(X,\mathbb{Z})^\psi\) is contained entirely in \(\mathrm{NS}(X_{\overline{\mathbb{Q}}})\). \par More generally, on any projective hyperk\"ahler variety \(X\) of dimension \(2n\), a \(\mathbb{Q}\)-rational ample divisor \(H\) induces a \(G_{\mathbb{Q}}\)-invariant Lefschetz pairing \(B_H(x,y)=\int_X x\cup y\cup c_1(H)^{2n-2}\). Letting \(b_X\) denote the bilinear form associated with the Beauville--Bogomolov--Fujiki quadratic form \(q_X\) and \(c_X\in\mathbb{Q}_{>0}\) the Fujiki constant (satisfying \(\int_X\alpha^{2n}=c_X q_X(\alpha)^n\)), the polarised Fujiki relation yields the identity \[ B_H(x,y)=\frac{c_X}{2n-1}\bigl(q_X(H)^{n-1}\,b_X(x,y)+2(n-1)\,q_X(H)^{n-2}\,b_X(H,x)\,b_X(H,y)\bigr). \] Since \(c_X>0\) and \(q_X(H)>0\), the form \(B_H\) is positive definite on \(\mathbb{R}H\) and negative definite on \(H^{\perp_{b_X}}\cap\bigl(\mathrm{NS}(X_{\overline{\mathbb{Q}}})\otimes_{\mathbb{Z}}\mathbb{R}\bigr)\) (by the Hodge index theorem for \(q_X\)), and these two subspaces are \(B_H\)-orthogonal; hence \(B_H\) is non-degenerate on \(V_{\mathrm{alg}}\). For any \(y\in T(X)\) and \(x\in\mathrm{NS}(X_{\overline{\mathbb{Q}}})\) one has \(b_X(H,y)=b_X(x,y)=0\), whence \(B_H(x,y)=0\). Since \(H^2(X,\mathbb{Q})=\bigl(\mathrm{NS}(X_{\overline{\mathbb{Q}}})\otimes_{\mathbb{Z}}\mathbb{Q}\bigr)\oplus\bigl(T(X)\otimes_{\mathbb{Z}}\mathbb{Q}\bigr)\), the \(B_H\)-orthogonal complement \(V_{\mathrm{tr}}\) of \(V_{\mathrm{alg}}\) in \(H^2(X_{\overline{\mathbb{Q}}},\overline{\mathbb{Q}}_\ell(1))\) is \(G_{\mathbb{Q}}\)-stable and corresponds, under Artin's comparison isomorphism, to \(T(X)\otimes_{\mathbb{Z}}\overline{\mathbb{Q}}_\ell(1)\). Thus, specialising to \(2n=4\) (where \(c_1(H)^{2n-2}=c_1(H)^2\)), one obtains a \(G_{\mathbb{Q}}\)-equivariant direct sum \(H^2(X_{\overline{\mathbb{Q}}},\overline{\mathbb{Q}}_\ell(1))=V_{\mathrm{alg}}\oplus V_{\mathrm{tr}}\). \par 
Since \(m\) is prime, \(\operatorname{Im}(\chi)=(\mathbb{Z}/m\mathbb{Z})^\times\) partitions \(\mathbb{Z}/m\mathbb{Z}\) into the trivial orbit \([0]=\{0\}\) and a single non-trivial orbit \([1]=\{1,\dots,m-1\}\) of size \(\varphi(m)=m-1\). Decomposing into orbit sectors yields \begin{equation} H^2(X_{\overline{\mathbb{Q}}},\overline{\mathbb{Q}}_\ell(1))[\zeta_m^0]=V_{\mathrm{alg}}[\zeta_m^0], \qquad H^2(X_{\overline{\mathbb{Q}}},\overline{\mathbb{Q}}_\ell(1))[[1]]=V_{\mathrm{alg}}[[1]]\oplus V_{\mathrm{tr}}, \tag{5.1} \end{equation} where \(\dim_{\overline{\mathbb{Q}}_\ell}V_{\mathrm{alg}}[\zeta_m^0]=\operatorname{rank}H^2(X,\mathbb{Z})^\psi\). Define the invariant rank and the Picard rank jump \[ r_0:=\operatorname{rank}H^2(X,\mathbb{Z})^\psi, \qquad \Delta_\psi:=\rho(X_{\overline{\mathbb{Q}}})-r_0=\dim_{\overline{\mathbb{Q}}_\ell}V_{\mathrm{alg}}[[1]]\ge 0. \] On a generic member of each moduli family classified by Mongardi--Tari--Wandel [16] one has \(\Delta_\psi=0\), whereas on special fibres over \(\mathbb{Q}\) excess algebraic classes may appear in \(V_{\mathrm{alg}}[[1]]\). \par To control the Galois invariants on the non-trivial sectors of the full cohomology \(H^2\), we invoke Andr\'e's results for projective hyperk\"ahler varieties with \(b_2(X)>3\) [1]: for any such \(X\) defined over a number field \(E\subset\overline{\mathbb{Q}}\) (in particular for \(E=\mathbb{Q}\) and \(E=K\)), the \(G_E\)-representation on \(H^2(X_{\overline{\mathbb{Q}}},\mathbb{Q}_\ell(1))\) is semisimple and the cycle class map induces an isomorphism \(H^2(X_{\overline{\mathbb{Q}}},\mathbb{Q}_\ell(1))^{G_E}=c_1\bigl(\mathrm{NS}(X_{\overline{\mathbb{Q}}})\otimes_{\mathbb{Z}}\mathbb{Q}_\ell\bigr)^{G_E}\). Since \(G_E\) acts trivially on the coefficient field \(\overline{\mathbb{Q}}_\ell\), extending coefficients from \(\mathbb{Q}_\ell\) to \(\overline{\mathbb{Q}}_\ell\) commutes with taking \(G_E\)-invariants and yields \[ H^2(X_{\overline{\mathbb{Q}}},\overline{\mathbb{Q}}_\ell(1))^{G_E}=V_{\mathrm{alg}}^{G_E}, \] or equivalently \(V_{\mathrm{tr}}^{G_E}=0\).

\bigskip \noindent\textbf{Theorem 5.1.} Let \(X/\mathbb{Q}\) be a hyperk\"ahler fourfold of generalised Kummer deformation type admitting a faithful non-symplectic automorphism \(\psi\) of prime order \(m\ge 3\) as above. Then: \begin{enumerate} \item[\textup{(1)}] \textbf{Algebraic layer.} One has \(T(X)^\psi=0\) and \(m-1\mid\Delta_\psi\), with \(\dim_{\overline{\mathbb{Q}}_\ell}V_{\mathrm{alg}}[\zeta_m^k]=\Delta_\psi/(m-1)\) for every \(k\in\{1,\dots,m-1\}\). The global pole order of \(L(V_{\mathrm{alg}},s)\) at \(s=1\) satisfies the sandwich bound \begin{equation} r_{\mathrm{alg}}(0)\le\mathrm{ord}_{s=1}L(V_{\mathrm{alg}},s)=r_{\mathrm{alg}}(0)+\dim_{\overline{\mathbb{Q}}_\ell}V_{\mathrm{alg}}[\zeta_m^1]^{G_K}\le r_{\mathrm{alg}}(0)+\frac{\Delta_\psi}{m-1}. \tag{5.2} \end{equation} In particular, if either \(\Delta_\psi=0\) or the Galois splitting field \(F/\mathbb{Q}\) of \(\mathrm{NS}(X_{\overline{\mathbb{Q}}})\) does not contain \(K=\mathbb{Q}(\zeta_m)\), then \(\mathrm{ord}_{s=1}L(V_{\mathrm{alg}},s)=r_{\mathrm{alg}}(0)\).
\item[\textup{(2)}] \textbf{Full-cohomology layer.} On the full second \'etale cohomology the Galois invariants of the non-trivial sectors are purely algebraic: \[ \bigl(H^2(X_{\overline{\mathbb{Q}}},\overline{\mathbb{Q}}_\ell(1))[[1]]\bigr)^{G_{\mathbb{Q}}}=V_{\mathrm{alg}}[[1]]^{G_{\mathbb{Q}}}, \qquad \bigl(H^2(X_{\overline{\mathbb{Q}}},\overline{\mathbb{Q}}_\ell(1))[\zeta_m^k]\bigr)^{G_K}=V_{\mathrm{alg}}[\zeta_m^k]^{G_K}\quad(k\neq 0). \] When \(\Delta_\psi=0\) (in particular, whenever \(\mathbb{Q}(\zeta_m)\not\subset F\)), one has \(\bigl(H^2(X_{\overline{\mathbb{Q}}},\overline{\mathbb{Q}}_\ell(1))[[1]]\bigr)^{G_{\mathbb{Q}}}=0\) and \(\bigl(H^2(X_{\overline{\mathbb{Q}}},\overline{\mathbb{Q}}_\ell(1))[\zeta_m^k]\bigr)^{G_K}=0\) for all \(k\in\{1,\dots,m-1\}\), and \(H^2(X_{\overline{\mathbb{Q}}},\overline{\mathbb{Q}}_\ell(1))^{G_{\mathbb{Q}}}=V_{\mathrm{alg}}[\zeta_m^0]^{G_{\mathbb{Q}}}\). \end{enumerate}

\medskip \noindent\textbf{Proof.} Step~1. Since \(\psi\) is non-symplectic of prime order \(m\ge 3\), \(T(X)^\psi=0\) as proved above, so \(P_0\) annihilates \(V_{\mathrm{tr}}\) and maps \(H^2(X_{\overline{\mathbb{Q}}},\overline{\mathbb{Q}}_\ell(1))\) onto \(c_1\bigl(H^2(X,\mathbb{Z})^\psi\otimes_{\mathbb{Z}}\overline{\mathbb{Q}}_\ell\bigr)=V_{\mathrm{alg}}[\zeta_m^0]\). This gives (5.1) with \(\dim_{\overline{\mathbb{Q}}_\ell}V_{\mathrm{alg}}[[1]]=\Delta_\psi\). Applying Proposition~2.6 to the orbit \([1]\) (where \(d_1=m\) and \(K_1=K\)) yields \(\Delta_\psi=(m-1)\dim_{\overline{\mathbb{Q}}_\ell}V_{\mathrm{alg}}[\zeta_m^k]\) for all \(k\neq 0\), whence \(m-1\mid\Delta_\psi\) (cf.\ [5, 16] for the lattice-theoretic viewpoint). \par Step~2. Because \([0]=\{0\}\) is fixed by \(\operatorname{Im}(\chi)\), Lemma~2.5 implies that \(P_{[0]}=P_0\) and \(P_{[1]}=\mathrm{id}-P_0\) commute with \(\rho_\ell(G_{\mathbb{Q}})\), while each \(P_k\) commutes with \(\rho_\ell(G_K)\) by Lemma~2.4(2). By Corollary~3.5 and Proposition~3.4, \[ \mathrm{ord}_{s=1}L(V_{\mathrm{alg}},s)=r_{\mathrm{alg}}(0)+r_{\mathrm{alg}}([1]) \] with \(r_{\mathrm{alg}}([1])=\dim_{\overline{\mathbb{Q}}_\ell}V_{\mathrm{alg}}[\zeta_m^1]^{G_K}\le\dim_{\overline{\mathbb{Q}}_\ell}V_{\mathrm{alg}}[\zeta_m^1]=\Delta_\psi/(m-1)\), proving (5.2). If \(K=\mathbb{Q}(\zeta_m)\not\subset F\), Corollary~2.7 forces \(V_{\mathrm{alg}}[[1]]=0\) and hence \(\Delta_\psi=0\). \par Step~3. Since the conjugation relation of Definition~2.1 holds on all of \(H^2(X_{\overline{\mathbb{Q}}},\overline{\mathbb{Q}}_\ell(1))\), the same calculation as in Lemmas~2.4--2.5 shows that \(P_{[1]}\) commutes with \(G_{\mathbb{Q}}\) and each \(P_k\) commutes with \(G_K\) on \(H^2(X_{\overline{\mathbb{Q}}},\overline{\mathbb{Q}}_\ell(1))\). By Andr\'e [1] (applicable since \(b_2(X)>3\)) one has \(V_{\mathrm{tr}}^{G_{\mathbb{Q}}}=V_{\mathrm{tr}}^{G_K}=0\). Taking \(G_{\mathbb{Q}}\)- and \(G_K\)-invariants in (5.1) therefore eliminates \(V_{\mathrm{tr}}\) and proves the pure algebraicity and concentration statements of part~(2). \textbf{Q.E.D.}

\medskip Since Steps~1--3 rely only on \(T(X)^\psi=0\), Case~B induction, and Andr\'e [1], both \textup{(1)} and \textup{(2)} hold for any projective hyperk\"ahler variety with \(b_2(X)>3\) admitting an odd prime-order non-symplectic automorphism in Case~B of Definition~2.1 (generalised to composite order in Section~5.3 and refined in Section~5.4).

\bigskip \noindent\textbf{Proposition 5.2.} Let \(X/\mathbb{Q}\) be a hyperk\"ahler fourfold of generalised Kummer deformation type admitting a faithful symplectic automorphism \(\psi\) of prime order \(m\ge 3\) as in Definition~2.1. Then \(V_{\mathrm{tr}}\subset H^2(X_{\overline{\mathbb{Q}}},\overline{\mathbb{Q}}_\ell(1))[\zeta_m^0]\), while the non-trivial complement \[ \bigoplus_{k=1}^{m-1}H^2(X_{\overline{\mathbb{Q}}},\overline{\mathbb{Q}}_\ell(1))[\zeta_m^k]=\bigoplus_{k=1}^{m-1}V_{\mathrm{alg}}[\zeta_m^k] \] is purely algebraic of dimension \(7-\operatorname{rank}H^2(X,\mathbb{Z})^\psi\) divisible by \(m-1\). Its contribution to \(\mathrm{ord}_{s=1}L(V_{\mathrm{alg}},s)\) is \(\sum_{k=1}^{m-1}r_{\mathrm{alg}}(k)\) in Case~A, and \(r_{\mathrm{alg}}([1])=\dim_{\overline{\mathbb{Q}}_\ell}V_{\mathrm{alg}}[\zeta_m^1]^{G_K}\le\bigl(7-\operatorname{rank}H^2(X,\mathbb{Z})^\psi\bigr)/(m-1)\) in Case~B.

\medskip \noindent\textbf{Proof.} Since \(\psi\) acts as the identity on \(H^{2,0}(X)\), it acts trivially on the minimal integral sub-Hodge structure \(T(X)\), so \(T(X)\subset H^2(X,\mathbb{Z})^\psi\) and \(V_{\mathrm{tr}}\subset H^2(X_{\overline{\mathbb{Q}}},\overline{\mathbb{Q}}_\ell(1))[\zeta_m^0]\). Its orthogonal complement \(\bigl(H^2(X,\mathbb{Z})^\psi\bigr)^\perp\) is therefore contained in \(\mathrm{NS}(X_{\overline{\mathbb{Q}}})\), so \(\bigoplus_{k=1}^{m-1}H^2(X_{\overline{\mathbb{Q}}},\overline{\mathbb{Q}}_\ell(1))[\zeta_m^k]\) lies entirely in \(V_{\mathrm{alg}}\) and has dimension \(b_2(X)-\operatorname{rank}H^2(X,\mathbb{Z})^\psi=7-\operatorname{rank}H^2(X,\mathbb{Z})^\psi\). Because \(\psi^m=\mathrm{id}\) on the rational coinvariant space with no trivial eigenvalue, its action decomposes into \(\mathbb{Q}[\mu_m]/(\Phi_m)\)-summands of rank \(m-1\), giving divisibility by \(m-1\). The pole contributions follow from Corollary~3.5 and Proposition~3.4. \textbf{Q.E.D.}

\subsection{Abelian Specialisation and a Case A Calabi--Yau Example}

Specialising the grid decomposition of Section~4 to a finite abelian automorphism group immediately yields a complete character decomposition.

\bigskip \noindent\textbf{Remark 5.3.} Let \(X/\mathbb{Q}\) be a smooth projective variety, and let \(A\subset\mathrm{Aut}(X_{\mathbb{Q}})\) be a finite abelian group acting faithfully on \(X\). Let \(\widehat{A}=\operatorname{Hom}(A,\overline{\mathbb{Q}}_\ell^\times)\) denote the character group of \(A\). Then the idempotents \(Q_\alpha:=\frac1{|A|}\sum_{a\in A}\alpha(a^{-1})a\) (\(\alpha\in\widehat{A}\)) decompose \(V_{\mathrm{alg}}\) into a complete orthogonal direct sum of \(G_{\mathbb{Q}}\)-subrepresentations \[ V_{\mathrm{alg}}=\bigoplus_{\alpha\in\widehat{A}}V_{\mathrm{alg}}[\alpha],\qquad V_{\mathrm{alg}}[\alpha]:=Q_\alpha\,V_{\mathrm{alg}}, \] and the global Artin \(L\)-function satisfies \[ L(V_{\mathrm{alg}},s)=\prod_{\alpha\in\widehat{A}}L(V_{\mathrm{alg}}[\alpha],s),\qquad \mathrm{ord}_{s=1}L(V_{\mathrm{alg}},s)=\sum_{\alpha\in\widehat{A}}\dim_{\overline{\mathbb{Q}}_\ell}V_{\mathrm{alg}}[\alpha]^{G_{\mathbb{Q}}}. \] (This follows directly from Proposition~4.3 and Theorem~4.6 by taking \(m=1\) and \(G=A\), since every irreducible representation of an abelian group is one-dimensional.)

\bigskip We now illustrate the cyclotomic decomposition with an explicit coordinate-permutation example on a Calabi--Yau threefold that exhibits both a split and an arithmetically twisted realisation of the same geometric \(\mu_3\)-symmetry in Case~A.

\medskip \noindent\textbf{Example 5.4.} Let \(X/\mathbb{Q}\) be a smooth projective Calabi--Yau threefold of Picard rank \(\rho(X_{\overline{\mathbb{Q}}})=3\) whose N\'eron--Severi group \(\mathrm{NS}(X_{\overline{\mathbb{Q}}})\) is generated by three divisor classes \(D_1,D_2,D_3\). Concretely, one may take a smooth complete intersection of three symmetric hypersurfaces of tri-degree \((1,1,1)\) in \(\mathbb{P}^2\times\mathbb{P}^2\times\mathbb{P}^2\) [8, 9]. By adjunction, the anticanonical class \(\mathcal{O}(3,3,3)\) of the ambient space restricts to a trivialisation of \(\omega_X\), while the Lefschetz hyperplane theorem applied to the three successive ample hypersurface sections yields \(h^1(\mathcal{O}_X)=h^2(\mathcal{O}_X)=0\) and identifies \(\mathrm{NS}(X_{\overline{\mathbb{Q}}})\) with the span of the pullbacks \(D_1,D_2,D_3\) of the three factor hyperplane classes, so that \(X\) is a Calabi--Yau threefold with \(\rho(X_{\overline{\mathbb{Q}}})=3\). Suppose that \(X\) admits a geometric automorphism \(\psi\in\mathrm{Aut}(X_{\mathbb{Q}})\) of order \(3\) defined over \(\mathbb{Q}\) (Case~A of Definition~2.1) that cyclically permutes the three generators: \[ \psi(D_1)=D_2,\qquad\psi(D_2)=D_3,\qquad\psi(D_3)=D_1. \] The cyclotomic projectors associated with \(\mu_3=\langle\psi\rangle\) act on \(V_{\mathrm{alg}}=\operatorname{Span}_{\overline{\mathbb{Q}}_\ell}(D_1,D_2,D_3)\) by \[ P_0=\frac13(1+\psi+\psi^2),\qquad P_1=\frac13(1+\zeta_3^{-1}\psi+\zeta_3^{-2}\psi^2),\qquad P_2=\frac13(1+\zeta_3^{-2}\psi+\zeta_3^{-1}\psi^2). \] Applying these projectors decomposes \(V_{\mathrm{alg}}\) into three one-dimensional cyclotomic sectors \begin{align*} V_{\mathrm{alg}}[\zeta_3^0]&=\operatorname{Span}_{\overline{\mathbb{Q}}_\ell}(v_0),\qquad v_0:=D_1+D_2+D_3,\\ V_{\mathrm{alg}}[\zeta_3^1]&=\operatorname{Span}_{\overline{\mathbb{Q}}_\ell}(v_1),\qquad v_1:=D_1+\zeta_3^2 D_2+\zeta_3 D_3,\\ V_{\mathrm{alg}}[\zeta_3^2]&=\operatorname{Span}_{\overline{\mathbb{Q}}_\ell}(v_2),\qquad v_2:=D_1+\zeta_3 D_2+\zeta_3^2 D_3. \end{align*} We compare two arithmetic structures over \(\mathbb{Q}\) compatible with \(\psi\):
\begin{enumerate} \item[\textup{(a)}] \textbf{Split realisation.} Suppose each divisor \(D_i\) is individually defined over \(\mathbb{Q}\). Then \(G_{\mathbb{Q}}\) acts trivially on \(V_{\mathrm{alg}}\), so each sector is a trivial one-dimensional representation. The sector \(L\)-functions are \(L(V_{\mathrm{alg}}[\zeta_3^k],s)=\zeta(s)\) for \(k=0,1,2\), and \[ \mathrm{ord}_{s=1}L(V_{\mathrm{alg}},s)=r_{\mathrm{alg}}(0)+r_{\mathrm{alg}}(1)+r_{\mathrm{alg}}(2)=1+1+1=3. \]
\item[\textup{(b)}] \textbf{Twisted realisation.} Let \(L/\mathbb{Q}\) be a cyclic cubic extension with \(\mathrm{Gal}(L/\mathbb{Q})=\langle\tau\rangle\cong\mathbb{Z}/3\mathbb{Z}\). Realise the ambient space as the Weil restriction \(\mathrm{Res}_{L/\mathbb{Q}}(\mathbb{P}^2_L)\), which becomes isomorphic to \(\mathbb{P}^2\times\mathbb{P}^2\times\mathbb{P}^2\) over \(L\) (and over \(\overline{\mathbb{Q}}\)), with \(\tau\) permuting the three factor pullbacks via \[ \tau(D_1)=D_2,\qquad\tau(D_2)=D_3,\qquad\tau(D_3)=D_1. \] \par The linear system of \(S_3\)-invariant sections of \(\mathcal{O}(1,1,1)\) is basepoint-free over \(\overline{\mathbb{Q}}\) (for any \((p_1,p_2,p_3)\in(\mathbb{P}^2(\overline{\mathbb{Q}}))^3\) one may choose a linear form \(f\) on \(\mathbb{P}^2_{\overline{\mathbb{Q}}}\) non-vanishing at all three points, yielding the symmetric section \(f\boxtimes f\boxtimes f\)), and its \(\mathbb{Q}\)-rational sections descend to \(\mathrm{Res}_{L/\mathbb{Q}}(\mathbb{P}^2_L)\). Since \(\mathbb{Q}\) is infinite, Bertini's theorem yields a smooth complete intersection \(X/\mathbb{Q}\) defined by \(\mathbb{Q}\)-rational symmetric equations on which the geometric cyclic factor shift \(\psi\) commutes with the arithmetic generator \(\tau\). Consequently \(\psi\in\mathrm{Aut}(X_{\mathbb{Q}})\) is defined over \(\mathbb{Q}\) (Case~A). Because the Galois action \(\rho_\ell(\tau)\) on \(V_{\mathrm{alg}}\) is \(\overline{\mathbb{Q}}_\ell\)-linear, on the sector basis vectors one has \[ \tau(v_0)=v_0,\qquad\tau(v_1)=\zeta_3 v_1,\qquad\tau(v_2)=\zeta_3^2 v_2. \] Hence \(V_{\mathrm{alg}}[\zeta_3^0]\) carries the trivial character, whereas \(V_{\mathrm{alg}}[\zeta_3^1]\) and \(V_{\mathrm{alg}}[\zeta_3^2]\) carry the non-trivial conjugate cubic characters \(\eta,\overline{\eta}\) of \(\mathrm{Gal}(L/\mathbb{Q})\) (corresponding, via Artin reciprocity, to a pair of primitive cubic Dirichlet characters). The sector \(L\)-functions are therefore \[ L(V_{\mathrm{alg}}[\zeta_3^0],s)=\zeta(s),\qquad L(V_{\mathrm{alg}}[\zeta_3^1],s)=L(s,\eta),\qquad L(V_{\mathrm{alg}}[\zeta_3^2],s)=L(s,\overline{\eta}), \] recovering the Dedekind zeta function \(L(V_{\mathrm{alg}},s)=\zeta_L(s)\). Here \(r_{\mathrm{alg}}(0)=1\) and \(r_{\mathrm{alg}}(1)=r_{\mathrm{alg}}(2)=0\), so the non-trivial sectors are holomorphic and non-vanishing at \(s=1\), and \[ \mathrm{ord}_{s=1}L(V_{\mathrm{alg}},s)=1. \] \end{enumerate}
\medskip By contrast with a generic member of the Dwork \(K3\) family studied in [10], where the pole concentrates in the trivial character of the geometric automorphism group, the same geometric \(\mu_3\)-action can produce either a fully split pole distribution \(1+1+1=3\) or a concentrated distribution \(1+0+0=1\) according to the arithmetic Galois action on the sectors.

\subsection{Composite Order and Non-Abelian Single-Cell Localisation}

We extend the odd prime-order analysis of Section~5.1 to cyclic actions of arbitrary order \(m\ge 2\) and to the non-abelian grid of Section~4. For the hyperk\"ahler results of this subsection (Theorem~5.5 and Proposition~5.6(1)), let \(X/\mathbb{Q}\) be a projective hyperk\"ahler variety of dimension \(2n\) (in particular, a hyperk\"ahler fourfold of generalised Kummer deformation type). As in Section~5.1 (applied with \(c_1(H)^{2n-2}\) in dimension \(2n\)), a \(\mathbb{Q}\)-rational ample divisor \(H\) yields the \(G_{\mathbb{Q}}\)-equivariant decomposition \(H^2(X_{\overline{\mathbb{Q}}},\overline{\mathbb{Q}}_\ell(1))=V_{\mathrm{alg}}\oplus V_{\mathrm{tr}}\) where \(V_{\mathrm{tr}}\) corresponds to \(T(X)\otimes_{\mathbb{Z}}\overline{\mathbb{Q}}_\ell(1)\). Let \(\mu_m=\langle\psi\rangle\) act faithfully on \(X\) as in Definition~2.1, and let \(d_*\mid m\) denote the non-symplectic order of \(\psi\), i.e., the exact order of the induced action of \(\psi^*\) on the one-dimensional space \(H^{2,0}(X)\). Thus \(\psi^*\) multiplies \(H^{2,0}(X)\) by a primitive \(d_*\)-th root of unity: the case \(d_*=m\) is purely non-symplectic, the case \(d_*=1\) is symplectic, and the case \(1<d_*<m\) is of mixed type, so that \(\psi^{d_*}\) is a non-trivial symplectic automorphism of \(X\); whenever \(\psi^{d_*}\) acts non-trivially on \(H^2(X,\mathbb{Z})\) (note that the action on \(H^2\) need not be faithful on generalised Kummer varieties), it produces non-zero purely algebraic orbits with \(d_k\nmid d_*\) (in particular \(d_k\neq d_*\), as in Proposition~5.12). \par
Prime-order non-symplectic automorphisms of \(K3^{[2]}\)-type are classified in [6], while those of \(\mathrm{Kum}_2\)-type are classified in [16]; by contrast, for generalised Kummer manifolds, faithfulness of the automorphism action on the full cohomology \(H^*(X,\mathbb{Z})\) (as opposed to merely on \(H^2\)) is proved in [18]. Explicit mixed-type \(\mathbb{Q}\)-models (such as \(m=6\), \(d_*=2\)) are constructed in Section~5.5. In Case~B (where \(\operatorname{Im}(\chi)=(\mathbb{Z}/m\mathbb{Z})^\times\)), since \(d_k=m/\gcd(m,k)\) is constant on each Galois orbit \([k]\subset\mathbb{Z}/m\mathbb{Z}\), the orbits are bijectively indexed by the positive divisors of \(m\); we write \([k_*]\) for the unique orbit with \(d_{k_*}=d_*\) (represented by \(k_*=m/d_*\)).

\bigskip \noindent\textbf{Theorem 5.5.} Let \(X/\mathbb{Q}\) be a projective hyperk\"ahler variety admitting a faithful action of \(\mu_m=\langle\psi\rangle\) of order \(m\ge 2\) in Case~B, with non-symplectic order \(d_*\mid m\) on \(H^{2,0}(X)\). For each orbit \([k]\subset\mathbb{Z}/m\mathbb{Z}\) set \[ r(d_k):=\dim_{\overline{\mathbb{Q}}_\ell}H^2(X_{\overline{\mathbb{Q}}},\overline{\mathbb{Q}}_\ell(1))[[k]] \] (so that \(r(1)=r_0=\operatorname{rank}H^2(X,\mathbb{Z})^\psi\)) and write \(\Delta_\psi:=\dim_{\overline{\mathbb{Q}}_\ell}V_{\mathrm{alg}}[[k_*]]\). Then: \begin{enumerate} \item[\textup{(1)}] \textbf{Divisor-stratified Hodge allocation.} The transcendental complement \(V_{\mathrm{tr}}\) is supported entirely in the single orbit sector \([k_*]\): \begin{equation} H^2(X_{\overline{\mathbb{Q}}},\overline{\mathbb{Q}}_\ell(1))[[k]]=V_{\mathrm{alg}}[[k]]\quad(d_k\neq d_*), \qquad H^2(X_{\overline{\mathbb{Q}}},\overline{\mathbb{Q}}_\ell(1))[[k_*]]=V_{\mathrm{alg}}[[k_*]]\oplus V_{\mathrm{tr}}. \tag{5.3} \end{equation} In particular, \(\Delta_\psi=\rho(X_{\overline{\mathbb{Q}}})-\sum_{[k]\neq[k_*]}r(d_k)\), \(\varphi(d_k)\mid r(d_k)\) for every \(d_k\neq d_*\), and \(\varphi(d_*)\mid\Delta_\psi\).\\

\item[\textup{(2)}] \textbf{Intermediate cyclotomic obstructions and multi-level pole sandwich.} If \(r(d_k)>0\) for some divisor \(d_k\neq d_*\) (or if \(\Delta_\psi>0\) for \(d_k=d_*\)), then the Galois splitting field \(F/\mathbb{Q}\) of \(\mathrm{NS}(X_{\overline{\mathbb{Q}}})\) contains \(K_k=\mathbb{Q}(\zeta_{d_k})\). Whenever \(r(d_k)>0\) for a divisor \(d_k\notin\{1,2,d_*\}\), this imposes a non-trivial intermediate cyclotomic obstruction \(\mathbb{Q}(\zeta_{d_k})\subset F\); in particular, in the mixed-type case \(1<d_*<m\), a purely algebraic orbit with \(d_k>d_*\) can force a strictly larger cyclotomic subfield \(\mathbb{Q}(\zeta_{d_k})\subset F\) than the transcendental sector field \(\mathbb{Q}(\zeta_{d_*})\). The global pole order of \(L(V_{\mathrm{alg}},s)\) at \(s=1\) satisfies \begin{equation} r_{\mathrm{alg}}(0)\le\mathrm{ord}_{s=1}L(V_{\mathrm{alg}},s)=\sum_{[k]}\dim_{\overline{\mathbb{Q}}_\ell}V_{\mathrm{alg}}[\zeta_m^k]^{G_{K_k}}\le\sum_{\substack{[k]\\d_k\neq d_*}}\frac{r(d_k)}{\varphi(d_k)}+\frac{\Delta_\psi}{\varphi(d_*)}. \tag{5.4} \end{equation}

\item[\textup{(3)}] \textbf{Full-cohomology concentration for \(b_2(X)>3\).} If \(b_2(X)>3\), then \[ \bigl(H^2(X_{\overline{\mathbb{Q}}},\overline{\mathbb{Q}}_\ell(1))[[k]]\bigr)^{G_{\mathbb{Q}}}=V_{\mathrm{alg}}[[k]]^{G_{\mathbb{Q}}} \] for every divisor \(d_k\mid m\). Moreover, the \([k_*]\)-orbit invariants \[ \bigl(H^2(X_{\overline{\mathbb{Q}}},\overline{\mathbb{Q}}_\ell(1))[[k_*]]\bigr)^{G_{\mathbb{Q}}} \] vanish whenever \(\Delta_\psi=0\) or \(\mathbb{Q}(\zeta_{d_*})\not\subset F\). The same vanishing holds for the individual sectors \(\bigl(H^2(X_{\overline{\mathbb{Q}}},\overline{\mathbb{Q}}_\ell(1))[\zeta_m^r]\bigr)^{G_{K_{k_*}}}\) with \(r\in[k_*]\). \end{enumerate}

\medskip \noindent\textbf{Proof.} For each orbit \([k]\), the orbit idempotent \[ P_{[k]}=\frac1m\sum_{j=0}^{m-1}\Bigl(\sum_{r\in[k]}\zeta_m^{-rj}\Bigr)\psi^j \] has rational coefficients because the inner sum is the cyclotomic trace \(\operatorname{Tr}_{\mathbb{Q}(\zeta_{d_k})/\mathbb{Q}}(\zeta_m^{-kj})\in\mathbb{Z}\). Consequently \(P_{[k]}\) defines an endomorphism of the rational Hodge structure \(H^2(X,\mathbb{Q})\). Since \(\psi^*\) acts on \(H^{2,0}(X)\) with primitive order \(d_*\) (and on \(H^{0,2}(X)\) with the inverse eigenvalue, which lies in the same orbit since \([-k_*]=[k_*]\)), one has \(P_{[k_*]}H^{2,0}(X)=H^{2,0}(X)\) and \(P_{[k]}(H^{2,0}(X)\oplus H^{0,2}(X))=0\) for all \(d_k\neq d_*\). The minimal rational sub-Hodge structure \(T(X)_{\mathbb{Q}}\subset H^2(X,\mathbb{Q})\) containing \(H^{2,0}(X)\) is therefore fixed by \(P_{[k_*]}\) and annihilated by \(P_{[k]}\) for every \(d_k\neq d_*\), whereas for every \(d_k\neq d_*\) the subspace \(P_{[k]}H^2(X,\mathbb{Q})\) is of pure type \((1,1)\) and hence algebraic by the Lefschetz \((1,1)\)-theorem. This proves (5.3). The divisibilities and intermediate splitting-field obstructions follow by applying Proposition~2.6 and Corollary~2.7 to each orbit, and the multi-level sandwich (5.4) is the sum of the sector-wise bounds of Proposition~3.4 (via Corollary~3.5).\par
For \(d_k\neq d_*\), the equality in part~(3) follows directly from (5.3). For the orbit \([k_*]\), it follows verbatim from Step~3 of Theorem~5.1 by taking \(G_{\mathbb{Q}}\)- and \(G_{K_{k_*}}\)-invariants in (5.3) and invoking \(V_{\mathrm{tr}}^{G_{\mathbb{Q}}}=V_{\mathrm{tr}}^{G_{K_{k_*}}}=0\) via [1] (applicable since \(b_2(X)>3\)). The vanishing when \(\Delta_\psi=0\) is immediate, and \(\mathbb{Q}(\zeta_{d_*})\not\subset F\) forces \(\Delta_\psi=0\) by Corollary~2.7. \textbf{Q.E.D.}

\medskip When \(m\ge 3\) is prime and \(d_*=m\), Theorem~5.5 recovers Theorem~5.1; when \(m\ge 3\) is prime and \(d_*=1\), it recovers the Case~B part of Proposition~5.2.

\bigskip We now combine the cyclotomic stratification with a commuting finite (generally non-abelian) subgroup \(G\subset\mathrm{Aut}(X_{\mathbb{Q}})\).

\medskip \noindent\textbf{Proposition 5.6.} Let \(X/\mathbb{Q}\) be a smooth projective variety equipped with a faithful action of \(\mu_m=\langle\psi\rangle\) as in Definition~2.1 and a commuting finite subgroup \(G\subset\mathrm{Aut}(X_{\mathbb{Q}})\). \begin{enumerate} \item[\textup{(1)}] \textbf{Single-cell confinement of \(V_{\mathrm{tr}}\).} Suppose that \(X\) is a projective hyperk\"ahler variety, \(\psi\) has non-symplectic order \(d_*\mid m\), and \(G\) consists of symplectic automorphisms. Under the two-parameter isotypic grid decomposition of \(H^2(X_{\overline{\mathbb{Q}}},\overline{\mathbb{Q}}_\ell(1))\), the transcendental part \(V_{\mathrm{tr}}\) is confined to the single grid cell indexed by \([k_*]\) and the trivial representation \(\mathbf{1}\in\widehat{G}\) (writing \([k_*]:=\{k_*\}\) in Case~A for uniformity): \[ V_{\mathrm{tr}}\subset H^2(X_{\overline{\mathbb{Q}}},\overline{\mathbb{Q}}_\ell(1))[\zeta_m^{k_*},\mathbf{1}]\quad\text{(Case~A)}, \qquad V_{\mathrm{tr}}\subset H^2(X_{\overline{\mathbb{Q}}},\overline{\mathbb{Q}}_\ell(1))[[k_*],\mathbf{1}]\quad\text{(Case~B)}. \] In Case~A one necessarily has \(d_*\in\{1,2\}\), with \(k_*=0\) if \(d_*=1\) and \(k_*=m/2\) if \(d_*=2\) (which requires \(m\) even). Consequently every grid cell with \(k\notin[k_*]\) or \(\rho\in\widehat{G}\setminus\{\mathbf{1}\}\) is purely algebraic: \[ H^2(X_{\overline{\mathbb{Q}}},\overline{\mathbb{Q}}_\ell(1))[\zeta_m^k,\rho]=V_{\mathrm{alg}}[\zeta_m^k,\rho]\qquad\text{whenever }k\notin[k_*]\text{ or }\rho\neq\mathbf{1}. \]

\item[\textup{(2)}] \textbf{All-or-nothing pole quantisation for multiplicity-one cells.} If a grid summand \((k,\rho)\) satisfies \(\dim_{\overline{\mathbb{Q}}_\ell}V_{\mathrm{alg}}[\zeta_m^k,\rho]=\dim\rho\) (so that \(\dim_{\overline{\mathbb{Q}}_\ell}M_{k,\rho}=1\)), then its contribution to the pole of \(L(V_{\mathrm{alg}},s)\) at \(s=1\) obeys the dichotomy \[ r_{\mathrm{alg}}(k,\rho)\in\{0,\dim\rho\}\quad\text{(Case~A)}, \qquad r_{\mathrm{alg}}([k],\rho)\in\{0,\dim\rho\}\quad\text{(Case~B)}, \] with all intermediate integers \(1,\dots,\dim\rho-1\) forbidden. More specifically, if \(\eta_{k,\rho}\) denotes the one-dimensional Galois character on \(M_{k,\rho}\), then \[ L(V_{\mathrm{alg}}[\zeta_m^k,\rho],s)=L(s,\eta_{k,\rho})^{\dim\rho}\quad\text{(Case~A)}, \qquad L(V_{\mathrm{alg}}[[k],\rho],s)=L_{K_k}(s,\eta_{k,\rho})^{\dim\rho}\quad\text{(Case~B)}, \] contributing \(\dim\rho\) to the global pole order if \(\eta_{k,\rho}\) is trivial and \(0\) otherwise. \end{enumerate}

\medskip \noindent\textbf{Proof.} Since every \(g\in G\) acts as the identity on \(H^{2,0}(X)\) (via both \(g^*\) and \((g^{-1})^*\)), the same holds on the minimal rational sub-Hodge structure \(T(X)_{\mathbb{Q}}\). The central idempotent \(Q_{\mathbf{1}}\) therefore fixes \(V_{\mathrm{tr}}\) pointwise, while \(Q_\rho V_{\mathrm{tr}}=0\) for every non-trivial \(\rho\in\widehat{G}\). In Case~A, \(\psi\in\mathrm{Aut}(X_{\mathbb{Q}})\) preserves the one-dimensional \(\mathbb{Q}\)-space \(H^0(X_{\mathbb{Q}},\Omega_{X/\mathbb{Q}}^2)\), so its eigenvalue on \(H^{2,0}(X)\) is necessarily \(\pm 1\) (\(d_*=1\) with \(k_*=0\), or \(d_*=2\) with \(k_*=m/2\) when \(m\) is even) and the corresponding projector \(P_{k_*}\) already has rational coefficients; combined with the single-orbit support of Theorem~5.5(1) in Case~B, this yields the single-cell confinement of part~(1). For part~(2), the hypothesis \(\dim_{\overline{\mathbb{Q}}_\ell}V_{\mathrm{alg}}[\zeta_m^k,\rho]=\dim\rho\) and Proposition~4.4 give \(\dim_{\overline{\mathbb{Q}}_\ell}M_{k,\rho}=1\). Since the Galois-invariant subspace of a one-dimensional representation has dimension in \(\{0,1\}\), Proposition~4.4 and Proposition~4.5 yield the stated dichotomy and character power formulae. \textbf{Q.E.D.}

\bigskip \noindent\textbf{Remark 5.7.} Proposition~5.6(2) applies directly to the Calabi--Yau threefold of Example~5.4 whenever the defining hypersurfaces are symmetric under the full permutation group \(G=S_3\) of the three factors. For any model \(X/\mathbb{Q}\) with \(S_3\subset\mathrm{Aut}(X_{\mathbb{Q}})\) (taking the trivial cyclic group \(m=1\) in Case~A, and writing \(V_{\mathrm{alg}}[\rho]:=V_{\mathrm{alg}}[\zeta_1^0,\rho]\) and \(r_{\mathrm{alg}}(\rho):=r_{\mathrm{alg}}(0,\rho)\)), \(V_{\mathrm{alg}}\) decomposes into the one-dimensional trivial sector \(V_{\mathrm{alg}}[\mathbf{1}]=\operatorname{Span}_{\overline{\mathbb{Q}}_\ell}(D_1+D_2+D_3)\) and the irreducible two-dimensional standard sector \[ V_{\mathrm{alg}}[\rho_{\mathrm{std}}]=\{c_1D_1+c_2D_2+c_3D_3\mid c_1+c_2+c_3=0\} \] of multiplicity one (\(\dim_{\overline{\mathbb{Q}}_\ell}M_{0,\rho_{\mathrm{std}}}=1\)). Since \(G_{\mathbb{Q}}\) fixes the \(S_3\)-invariant ample ray \(\mathbb{R}_{>0}(D_1+D_2+D_3)\) we have \(r_{\mathrm{alg}}(\mathbf{1})=1\), while Proposition~5.6(2) gives \(r_{\mathrm{alg}}(\rho_{\mathrm{std}})\in\{0,2\}\), so \[ \mathrm{ord}_{s=1}L(V_{\mathrm{alg}},s)=1+r_{\mathrm{alg}}(\rho_{\mathrm{std}})\in\{1,3\}. \]\par
Thus no \(\mathbb{Q}\)-model preserving the full \(S_3\)-symmetry can realise the intermediate pole order \(2\).

\medskip \noindent\textit{Note.} Integral lattice rigidity sharpens this dichotomy further on \(\mathrm{NS}(X_{\overline{\mathbb{Q}}})=\mathbb{Z}D_1\oplus\mathbb{Z}D_2\oplus\mathbb{Z}D_3\). Any matrix \(A\in\mathrm{GL}_3(\mathbb{Z})\) commuting with the \(S_3\)-permutation matrices has the form \(A=(a-b)I+bJ\) (\(a,b\in\mathbb{Z}\), where \(J\) is the all-ones matrix), with eigenvalues \(a+2b\) on \(V_{\mathrm{alg}}[\mathbf{1}]\) and \(a-b\) on \(V_{\mathrm{alg}}[\rho_{\mathrm{std}}]\). Since \(G_{\mathbb{Q}}\) has finite image and preserves the ample class \(D_1+D_2+D_3\), one must have \(a+2b=1\) and \(a-b\in\{\pm 1\}\), whence \(3b\in\{0,2\}\). Because \(b\in\mathbb{Z}\), the eigenvalue \(a-b=-1\) is impossible: every \(\mathbb{Q}\)-model with \(S_3\subset\mathrm{Aut}(X_{\mathbb{Q}})\) acts trivially on \(\mathrm{NS}(X_{\overline{\mathbb{Q}}})\) and has pole order \(3\). (Accordingly, the twisted Weil-restriction model of Example~5.4(b) preserves \(\mathbb{Z}/3\mathbb{Z}\subset\mathrm{Aut}(X_{\mathbb{Q}})\) rather than the full group \(S_3\) over \(\mathbb{Q}\).)

\subsection{Rank Enumeration, Galois Image Classification, and Unconditional
Holomorphy of $L(V_{\mathrm{alg}},s)$}

We refine the odd prime-order analysis of Section~5.1 by enumerating the possible ranks, classifying the Galois images on the non-trivial orbit sector, and deducing unconditional holomorphy of \(L(V_{\mathrm{alg}},s)\) for generalised Kummer fourfolds. Throughout this subsection let \(X/\mathbb{Q}\) be a hyperk\"ahler fourfold of generalised Kummer deformation type admitting a faithful non-symplectic automorphism \(\psi\) of prime order \(m\ge 3\) as in Case~B of Definition~2.1. Recall from Section~5.1 that \(r_0=\operatorname{rank}H^2(X,\mathbb{Z})^\psi\) and \(\Delta_\psi=\rho(X_{\overline{\mathbb{Q}}})-r_0\), so that \[ b_2(X)=7=r_0+\Delta_\psi+\operatorname{rank}T(X) \] with \(T(X)^\psi=0\) and \((m-1)\mid\Delta_\psi\) by Theorem~5.1.\par
Let \(H\in\mathrm{NS}(X_{\overline{\mathbb{Q}}})^{G_{\mathbb{Q}}}\) be the class of a \(\mathbb{Q}\)-rational ample divisor, and set \(H_0:=\sum_{j=0}^{m-1}\psi^j(H)\). Since each \(\psi^j(H)\) is ample, \(H_0\) is ample and \(\psi\)-invariant; moreover, by the conjugation relation of Definition~2.1, every \(\sigma\in G_{\mathbb{Q}}\) satisfies \(\sigma(\psi^j(H))=\psi^{\chi(\sigma)j}(H)\) and therefore permutes the summands, so \(\sigma(H_0)=H_0\). Hence \(c_1(H_0)\in V_{\mathrm{alg}}[\zeta_m^0]^{G_{\mathbb{Q}}}\) is non-zero, giving \(r_0\ge r_{\mathrm{alg}}(0)\ge 1\).
Recall from Section~5.1 that \(q_X\) denotes the Beauville--Bogomolov--Fujiki quadratic form on \(H^2(X,\mathbb{Z})\) [3] and \(c_X\in\mathbb{Q}_{>0}\) the Fujiki constant, satisfying \(D^4=c_X\,q_X(D)^2\) for all \(D\in\mathrm{NS}(X_{\overline{\mathbb{Q}}})\). Since the algebraic self-intersection number \(D^4\) is \(G_{\mathbb{Q}}\)-invariant, we have \(q_X(\sigma D)^2=q_X(D)^2\) identically on \(\mathrm{NS}(X_{\overline{\mathbb{Q}}})\otimes_{\mathbb{Z}}\mathbb{R}\) for every \(\sigma\in G_{\mathbb{Q}}\). Because the polynomial ring over \(\mathbb{R}\) is an integral domain, \(q_X(\sigma D)=\pm q_X(D)\) identically; evaluating at the \(G_{\mathbb{Q}}\)-invariant ample class \(H_0\) (for which \(q_X(H_0)>0\)) rules out the minus sign. Thus \(q_X\) is \(G_{\mathbb{Q}}\)-invariant on \(\mathrm{NS}(X_{\overline{\mathbb{Q}}})\). Moreover, by Theorem~5.1(1) one has \(H^2(X,\mathbb{Z})^\psi=\mathrm{NS}(X_{\overline{\mathbb{Q}}})^\psi\), which is \(G_{\mathbb{Q}}\)-stable by the Case~B conjugation relation. By the Hodge index theorem for \(q_X\) [3], \(\mathrm{NS}(X_{\overline{\mathbb{Q}}})\otimes_{\mathbb{Z}}\mathbb{R}\) has signature \((1,\rho(X_{\overline{\mathbb{Q}}})-1)\), so \(q_X\) is strictly negative definite on \(H_0^\perp\cap(\mathrm{NS}(X_{\overline{\mathbb{Q}}})\otimes_{\mathbb{Z}}\mathbb{R})\).

\bigskip \noindent\textbf{Proposition 5.8.} Let \(X/\mathbb{Q}\) be a hyperk\"ahler fourfold of generalised Kummer deformation type admitting a faithful non-symplectic automorphism \(\psi\) of prime order \(m\ge 3\) as in Case~B of Definition~2.1. Then necessarily \(m\in\{3,5,7\}\), and: \begin{enumerate} \item[\textup{(i)}] If \(m=7\), then \(r_0=1\), \(\Delta_\psi=0\), \(\operatorname{rank}T(X)=6\), \(F=\mathbb{Q}\), and \(L(V_{\mathrm{alg}},s)=\zeta(s)\). \item[\textup{(ii)}] If \(m=5\), then \(r_0=3\), \(\Delta_\psi=0\), \(\operatorname{rank}T(X)=4\), and \(V_{\mathrm{alg}}=V_{\mathrm{alg}}[\zeta_5^0]\). \item[\textup{(iii)}] If \(m=3\), then \((r_0,\Delta_\psi)\in\{(5,0),(3,0),(3,2),(1,0),(1,2),(1,4)\}\) (equivalently, \(r_0\in\{1,3,5\}\) and \(\Delta_\psi\in\{0,2,4\}\) with \(r_0+\Delta_\psi\le 5\)). \end{enumerate}

\medskip \noindent\textbf{Proof.} Since \(T(X)\neq 0\) and \(T(X)^\psi=0\), the rational vector space \(T(X)_{\mathbb{Q}}\) is a non-zero \(\mathbb{Q}[\mu_m]/(\Phi_m)\)-module, so \((m-1)\mid\operatorname{rank}T(X)\) and \(\operatorname{rank}T(X)\ge m-1\). Together with \(r_0\ge 1\), \((m-1)\mid\Delta_\psi\), and \(r_0+\Delta_\psi+\operatorname{rank}T(X)=7\), this yields \(m-1\le\operatorname{rank}T(X)\le 7-r_0\le 6\), forcing \(m\in\{3,5,7\}\). \begin{itemize} \item For \(m=7\), the divisibility \(6\mid\operatorname{rank}T(X)\ge 6\) and \(r_0\ge 1\) force \(\operatorname{rank}T(X)=6\), \(r_0=1\), and \(\Delta_\psi=0\). Thus \(\mathrm{NS}(X_{\overline{\mathbb{Q}}})\otimes_{\mathbb{Z}}\mathbb{Q}=\mathbb{Q}H_0\) is fixed pointwise by \(G_{\mathbb{Q}}\), giving \(F=\mathbb{Q}\) and \(L(V_{\mathrm{alg}},s)=\zeta(s)\). \item For \(m=5\), the divisibilities \(4\mid\operatorname{rank}T(X)\ge 4\) and \(4\mid\Delta_\psi\) with \(r_0\ge 1\) force \(\operatorname{rank}T(X)=4\), \(\Delta_\psi=0\), and \(r_0=3\), so \(V_{\mathrm{alg}}=V_{\mathrm{alg}}[\zeta_5^0]\). \item For \(m=3\), both \(\operatorname{rank}T(X)\ge 2\) and \(\Delta_\psi\ge 0\) are even, so \(r_0=7-(\Delta_\psi+\operatorname{rank}T(X))\in\{1,3,5\}\) and \(r_0+\Delta_\psi=7-\operatorname{rank}T(X)\le 5\), yielding precisely the six pairs in~\textup{(iii)}. \end{itemize} \textbf{Q.E.D.}

\bigskip We now classify the finite Galois image on the non-trivial orbit sector \(V_{\mathrm{alg}}[[1]]\) when \(m=3\) and \(\Delta_\psi>0\).

\medskip \noindent\textbf{Proposition 5.9.} Assume \(m=3\), \(K=\mathbb{Q}(\zeta_3)\), and \(\Delta_\psi>0\) (so \(\Delta_\psi\in\{2,4\}\)) .\par
Let \(\rho_{\ell,[1]}\colon G_{\mathbb{Q}}\to\mathrm{Aut}(V_{\mathrm{alg}}[[1]])\) denote the restriction of \(\rho_\ell\) to \(V_{\mathrm{alg}}[[1]]\), and set \(W_1:=P_1\bigl(\mathrm{NS}(X_{\overline{\mathbb{Q}}})\otimes_{\mathbb{Z}}K\bigr)\). Then \(G_K\) acts on \(W_1\) through a finite-image \(K\)-linear representation \(\varrho_1\colon G_K\to\mathrm{GL}_K(W_1)\) of dimension \(\Delta_\psi/2\) such that \(V_{\mathrm{alg}}[\zeta_3^1]\cong W_1\otimes_{K,\iota}\overline{\mathbb{Q}}_\ell\) as \(G_K\)-representations, and: \begin{enumerate} \item[\textup{(1)}] If \(\Delta_\psi=2\), then \(\operatorname{Im}(\varrho_1)\subset\mu_6\) is cyclic of order \(e\mid 6\), and \(\operatorname{Im}(\rho_{\ell,[1]})\) is isomorphic to the dihedral group \(D_e\) of order \(2e\) (with the convention \(D_1\cong C_2\) and \(D_2\cong C_2\times C_2\)). \item[\textup{(2)}] If \(\Delta_\psi=4\), then the projective image \(\overline{\Gamma}\) of \(\Gamma:=\operatorname{Im}(\varrho_1)\subset\mathrm{GL}_K(W_1)\cong\mathrm{GL}_2(K)\) in \(\mathrm{PGL}_2(K)\) belongs to \[ \{C_1,\,C_2,\,C_3,\,C_6,\,D_2,\,D_3,\,D_6,\,A_4\}. \] \end{enumerate}

\medskip \noindent\textbf{Proof.} Let \(L_1:=\mathrm{NS}(X_{\overline{\mathbb{Q}}})\cap\bigl(\mathrm{NS}(X_{\overline{\mathbb{Q}}})^\psi\bigr)^\perp\); since both \(q_X\) and \(\mathrm{NS}(X_{\overline{\mathbb{Q}}})^\psi\) are \(G_{\mathbb{Q}}\)- and \(\psi\)-invariant, \(L_1\) is a \(G_{\mathbb{Q}}\)- and \(\psi\)-stable free \(\mathbb{Z}\)-module of rank \(\Delta_\psi\) with \(c_1(L_1\otimes_{\mathbb{Z}}\overline{\mathbb{Q}}_\ell)=V_{\mathrm{alg}}[[1]]\). Because \(P_1=\frac13(1+\zeta_3^{-1}\psi+\zeta_3^{-2}\psi^2)\in K[\mu_3]\) and every \(\sigma\in G_K\) commutes with \(\psi\) on \(\mathrm{NS}(X_{\overline{\mathbb{Q}}})\) (since \(\chi(\sigma)=1\)), the \(K\)-linear extension of \(\rho_{\mathrm{NS}}|_{G_K}\) to \(\mathrm{NS}(X_{\overline{\mathbb{Q}}})\otimes_{\mathbb{Z}}K\) preserves \(W_1=P_1(L_1\otimes_{\mathbb{Z}}K)\) and induces a finite-image \(K\)-linear representation \(\varrho_1\colon G_K\to\mathrm{GL}_K(W_1)\). Extending scalars via \(\iota\colon K\hookrightarrow\overline{\mathbb{Q}}_\ell\) identifies \(W_1\otimes_{K,\iota}\overline{\mathbb{Q}}_\ell\) with \(V_{\mathrm{alg}}[\zeta_3^1]\) as \(G_K\)-representations, so \(\dim_K W_1=\Delta_\psi/2\) by Proposition~2.6.\\

\textup{(1)} Suppose \(\Delta_\psi=2\), so \(\dim_K W_1=1\). Then \(\operatorname{Im}(\varrho_1)\) is a finite subgroup of \(K^\times\) and hence lies in \(\mu(K)=\mu_6\), so \(\operatorname{Im}(\varrho_1)\cong C_e\) for some \(e\mid 6\). Complex conjugation on the scalar factor \(K\) fixes \(L_1\) pointwise and swaps \(P_1\) with \(P_2\), so \(L_1\otimes_{\mathbb{Z}}K=W_1\oplus W_2\) with \(G_K\) acting on \(W_2\) by the conjugate character \(\overline{\varrho_1}=\varrho_1^{-1}\); in particular \(\rho_{\ell,[1]}(G_K)\cong\operatorname{Im}(\varrho_1)\cong C_e\). Since \(H_0\in\mathrm{NS}(X_{\overline{\mathbb{Q}}})^\psi\), we have \(L_1\subset H_0^\perp\), so the \(G_{\mathbb{Q}}\)- and \(\psi\)-invariant form \(q_X\) is negative definite on \(L_1\otimes_{\mathbb{Z}}\mathbb{R}\cong\mathbb{R}^2\), embedding both \(\psi\) and \(\operatorname{Im}(\rho_{\ell,[1]})\) into \(O(2,\mathbb{R})\). Since \(\psi\) has order \(3\) with no fixed vectors on \(L_1\), it acts as a non-trivial rotation in \(\mathrm{SO}(2,\mathbb{R})\setminus\{\pm I\}\). Every \(\sigma\in G_K\) commutes with \(\psi\) and therefore lies in \(\mathrm{SO}(2,\mathbb{R})\). For any \(\sigma\in G_{\mathbb{Q}}\setminus G_K\), Definition~2.1 gives \(\rho_{\ell,[1]}(\sigma)\psi\rho_{\ell,[1]}(\sigma)^{-1}=\psi^{-1}\neq\psi\); since \(\mathrm{SO}(2,\mathbb{R})\) is abelian, \(\rho_{\ell,[1]}(\sigma)\) lies in \(O(2,\mathbb{R})\setminus\mathrm{SO}(2,\mathbb{R})\) and is therefore a reflection of order \(2\) inverting \(\rho_{\ell,[1]}(G_K)\cong C_e\). Because \([G_{\mathbb{Q}}:G_K]=2\), we conclude that \(\operatorname{Im}(\rho_{\ell,[1]})\cong D_e\).\\

\textup{(2)} Suppose \(\Delta_\psi=4\), so \(\dim_K W_1=2\) and \(\Gamma=\operatorname{Im}(\varrho_1)\subset\mathrm{GL}_2(K)\). Let \(g\in\Gamma\) be any element whose image in \(\overline{\Gamma}\subset\mathrm{PGL}_2(K)\) has order \(n\ge 1\). Then the eigenvalues of \(g\) in \(\overline{\mathbb{Q}}^\times\) have the form \(\alpha,\zeta_n\alpha\) for a primitive \(n\)-th root of unity \(\zeta_n\), so \[ \zeta_n+\zeta_n^{-1}=\frac{\operatorname{tr}(g)^2}{\det(g)}-2\in K\cap\mathbb{R}=\mathbb{Q}. \] Since \([\mathbb{Q}(\zeta_n+\zeta_n^{-1}):\mathbb{Q}]=\varphi(n)/2\) for \(n\ge 3\), this forces \(\varphi(n)\le 2\), whence \(n\in\{1,2,3,4,6\}\). If \(n=4\), then \(\zeta_4+\zeta_4^{-1}=0\) and hence \(\operatorname{tr}(g)^2=2\det(g)\). Because \(g\in\mathrm{GL}_2(K)\) has finite order, \(\det(g)\in\mu(K)=\mu_6\subset\mathcal{O}_K^\times\) is non-zero (so \(\operatorname{tr}(g)\neq 0\)). As the prime \(2\) is inert in \(K=\mathbb{Q}(\zeta_3)\), the normalised \(2\)-adic valuation \(v_2\) on \(K^\times\) satisfies \(v_2(2)=1\) and \(v_2(\det(g))=0\), giving the contradiction \(2v_2(\operatorname{tr}(g))=1\). Thus \(n\neq 4\), and every element of \(\overline{\Gamma}\) has order in \(\{1,2,3,6\}\). By the classification of finite subgroups of \(\mathrm{PGL}_2(\mathbb{C})\) (cyclic, dihedral, \(A_4\), \(S_4\), \(A_5\)), the groups \(S_4\) (containing elements of order \(4\)), \(A_5\) (containing elements of order \(5\)), and all \(C_n,D_n\) with \(n\notin\{1,2,3,6\}\) are excluded, leaving precisely \(\{C_1,C_2,C_3,C_6,D_2,D_3,D_6,A_4\}\). \textbf{Q.E.D.}

\bigskip The classification yields unconditional holomorphy of the associated Artin \(L\)-functions.

\medskip \noindent\textbf{Theorem 5.10.} Let \(X/\mathbb{Q}\) be as in Proposition~5.8 with \(m\in\{5,7\}\), or with \(m=3\) and \(r_0\le 3\) (which includes all cases with \(\Delta_\psi>0\)). Then for every Galois orbit \([k]\), the Artin \(L\)-function \(L(V_{\mathrm{alg}}[[k]],s)\) is holomorphic on \(\mathbb{C}\setminus\{1\}\), and consequently the global Artin \(L\)-function \(L(V_{\mathrm{alg}},s)\) is holomorphic on \(\mathbb{C}\setminus\{1\}\). Moreover, when \(m=3\), \(\Delta_\psi=4\), and \(\overline{\Gamma}\cong A_4\), the orbit \(L\)-function \(L(V_{\mathrm{alg}}[[1]],s)\) is an entire function.

\medskip \noindent\textbf{Proof.} We treat the trivial and non-trivial orbit sectors separately.\par
For the trivial sector \(V_{\mathrm{alg}}[\zeta_m^0]\), Proposition~5.8 and the hypothesis give \(r_0\in\{1,3\}\). Decompose \[ V_{\mathrm{alg}}[\zeta_m^0]=\operatorname{Span}_{\overline{\mathbb{Q}}_\ell}\bigl(c_1(H_0)\bigr)\oplus U_0, \] where \(U_0:=c_1(H_0)^\perp\cap V_{\mathrm{alg}}[\zeta_m^0]\) has dimension \(r_0-1\in\{0,2\}\). If \(r_0=1\), then \(U_0=0\) and \(L(V_{\mathrm{alg}}[\zeta_m^0],s)=\zeta(s)\) is holomorphic on \(\mathbb{C}\setminus\{1\}\). If \(r_0=3\), then \(U_0\) arises from the rank-\(2\) lattice \(H_0^\perp\cap\mathrm{NS}(X_{\overline{\mathbb{Q}}})^\psi\) on which the \(G_{\mathbb{Q}}\)-invariant form \(q_X\) is negative definite; hence the finite Galois image on \(U_0\) embeds into \(O(2,\mathbb{R})\) and is cyclic or dihedral. Every irreducible \(G_{\mathbb{Q}}\)-constituent of \(U_0\) is therefore either one-dimensional or induced from a one-dimensional character of a quadratic extension of \(\mathbb{Q}\), so \(L(U_0,s)\) is a product of abelian Artin \(L\)-functions and is holomorphic on \(\mathbb{C}\setminus\{1\}\) [17]. Thus \(L(V_{\mathrm{alg}}[\zeta_m^0],s)=\zeta(s)\,L(U_0,s)\) is holomorphic on \(\mathbb{C}\setminus\{1\}\).\par
For the non-trivial orbit sector \(V_{\mathrm{alg}}[[1]]\), if \(\Delta_\psi=0\) (which holds automatically for \(m\in\{5,7\}\) by Proposition~5.8), then \(V_{\mathrm{alg}}[[1]]=0\) and \(L(V_{\mathrm{alg}}[[1]],s)=1\). Assume now that \(m=3\) and \(\Delta_\psi\in\{2,4\}\). By Definition~2.10 and Proposition~5.9, we have \(L(V_{\mathrm{alg}}[[1]],s)=L_K(\varrho_1,s)\). \begin{itemize} \item If \(\Delta_\psi=2\), then \(\varrho_1\) is a one-dimensional character of \(G_K\) of order \(e\mid 6\), so \(L_K(\varrho_1,s)\) is an abelian Artin \(L\)-function over \(K\), holomorphic on \(\mathbb{C}\setminus\{1\}\) (and entire if \(e>1\)) [17]. \item If \(\Delta_\psi=4\), we examine the projective image \(\overline{\Gamma}\) from Proposition~5.9(2): \begin{itemize} \item If \(\overline{\Gamma}\) is cyclic, then \(\Gamma\) is a central extension of a cyclic group and is therefore abelian; hence \(\varrho_1\) splits over \(\overline{\mathbb{Q}}_\ell\) into two one-dimensional characters of \(G_K\), and \(L_K(\varrho_1,s)\) is holomorphic on \(\mathbb{C}\setminus\{1\}\) [17]. \item If \(\overline{\Gamma}\cong D_e\) (\(e\in\{2,3,6\}\)), then \(\varrho_1\) is necessarily irreducible (otherwise \(\Gamma\) would be simultaneously diagonalisable over \(\overline{\mathbb{Q}}_\ell\), forcing its projective image \(\overline{\Gamma}\) to embed into \(\overline{\mathbb{Q}}_\ell^\times\) and hence to be cyclic). The preimage \(\Gamma_0\subset\Gamma\) of an index-\(2\) cyclic subgroup of \(D_e\) is a central extension of a cyclic group, hence an abelian normal subgroup of index \(2\) in \(\Gamma\) that does not act by scalars (as its projective image has order \(e\ge 2\)). By Clifford's theorem [19], \(\varrho_1\) is induced from a one-dimensional character \(\eta\) of a quadratic extension \(E/K\) (which is necessarily non-trivial since \(\varrho_1\) is irreducible), so \(L_K(\varrho_1,s)=L_E(\eta,s)\) is entire [17]. \item If \(\overline{\Gamma}\cong A_4\), then \(\varrho_1\) is an irreducible two-dimensional representation of \(G_K\) of tetrahedral type (it is irreducible since \(A_4\) is non-abelian, and not induced from a quadratic extension since \(A_4\) has no subgroup of index \(2\)). By Langlands' base-change theorem [14], \(\varrho_1\) corresponds to a cuspidal automorphic representation of \(\mathrm{GL}_2(\mathbb{A}_K)\), and hence \(L(V_{\mathrm{alg}}[[1]],s)=L_K(\varrho_1,s)\) is entire. \end{itemize} \end{itemize} Finally, by Definition~2.10, \(L(V_{\mathrm{alg}},s)=L(V_{\mathrm{alg}}[\zeta_m^0],s)\,L(V_{\mathrm{alg}}[[1]],s)\) is holomorphic on \(\mathbb{C}\setminus\{1\}\). \textbf{Q.E.D.}

\medskip \noindent\textit{Note.} In the remaining case \(m=3\) and \(r_0=5\) (where \(\Delta_\psi=0\) by Proposition~5.8(iii)), the finite Galois image on the negative-definite rank-\(4\) lattice \(L_0:=H_0^\perp\cap\mathrm{NS}(X_{\overline{\mathbb{Q}}})^\psi\) embeds into its integral orthogonal group \(O(L_0,q_X|_{L_0})\). For a negative-definite rank-\(4\) lattice, this group can admit non-solvable finite subgroups (such as \(S_5\) or \(A_5\times\{\pm 1\}\)), potentially producing twisted four-dimensional irreducible representations \(V_4\otimes\varepsilon\) (with \(V_4\) the standard four-dimensional representation of \(A_5\) and \(\varepsilon\) a non-trivial quadratic character), for which unconditional holomorphy of \(L(V_{\mathrm{alg}},s)\) on \(\mathbb{C}\setminus\{1\}\) remains open in general. 

\subsection{Explicit $\mathbb{Q}$-Models}

As in Section~2.1, we write \(\psi^*\) when emphasizing pullback on differential forms or cycle classes. We construct two explicit families of generalised Kummer fourfolds over \(\mathbb{Q}\) realising the Galois images, intermediate cyclotomic obstructions, and pole-order bounds of Sections~5.1, 5.3 and~5.4.\par
For any \(c\in\mathbb{Q}^\times\), let \(E_c/\mathbb{Q}\) be the elliptic curve \(y^2=x^3+c\) with invariant differential \(\omega_c:=\frac{dx}{2y}\) and complex multiplication by \(\mathbb{Z}[\zeta_3]\). Fix \(K:=\mathbb{Q}(\zeta_3)=\mathbb{Q}(\zeta_6)\), where \(\zeta_6:=-\zeta_3^2\) satisfies \(\zeta_6^2=\zeta_3\) and \(\zeta_6^3=-1\). The morphisms \[ \alpha_3(x,y):=(\zeta_3 x,y),\qquad \alpha_6(x,y):=(\zeta_3^2 x,-y),\qquad \beta(x,y):=(\zeta_3 x,-y)=\alpha_6^{-1}(x,y) \] are defined over \(K\), fix the point at infinity, and are therefore group automorphisms of \(E_c\) of orders \(3\), \(6\), and \(6\), respectively. They act on \(\omega_c\) via \[ \alpha_3^*(\omega_c)=\zeta_3\omega_c=\zeta_6^2\omega_c,\qquad \alpha_6^*(\omega_c)=-\zeta_3^2\omega_c=\zeta_6\omega_c. \] Under the complex conjugation \(\tau\in\mathrm{Gal}(K/\mathbb{Q})\) (for which \(\chi(\tau)=-1\) modulo \(3\) and \(6\)), one has \({}^\tau\alpha_3=\alpha_3^{-1}\) and \({}^\tau\alpha_6=\alpha_6^{-1}\).\par
For any two elliptic curves \(E_1,E_2\) over \(\mathbb{Q}\), set \(A:=E_1\times E_2\). The Hilbert scheme \(\mathrm{Hilb}^3(A)\) and the summation morphism \(\Sigma\colon\mathrm{Hilb}^3(A)\to A\) are defined over \(\mathbb{Q}\), so the generalised Kummer fourfold \(X:=\mathrm{Kum}_2(A)=\Sigma^{-1}(0)\) is a smooth projective hyperk\"ahler fourfold over \(\mathbb{Q}\). \par
Any product of group automorphisms \(\psi=\psi_1\times\psi_2\in\mathrm{Aut}_{\mathrm{grp}}(A)\) commutes with \(\Sigma\) and therefore descends to an automorphism of \(X\). By Beauville's decomposition [3], \[ H^2(X,\mathbb{Z})\cong H^2(A,\mathbb{Z})\oplus\mathbb{Z}\delta \] is an equivariant orthogonal direct sum of integral Hodge structures, where \(2\delta\) is the class of the \(\mathbb{Q}\)-rational exceptional divisor of \(\mathrm{Kum}_2(A)\to A^{(3)}_0\) (so \(\psi^*\delta=\delta\) and \(G_{\mathbb{Q}}\) fixes \(\delta\)). Writing \(D_1:=[E_1\times\{0\}]\) and \(D_2:=[\{0\}\times E_2]\), we have the \(G_{\mathbb{Q}}\)- and \(\psi^*\)-equivariant K\"unneth decomposition \[ \mathrm{NS}(X_{\overline{\mathbb{Q}}})=\mathbb{Z}D_1\oplus\mathbb{Z}D_2\oplus\mathbb{Z}\delta\oplus\bigl(\mathrm{NS}(A_{\overline{\mathbb{Q}}})\cap\bigl(H^1(E_1,\mathbb{Z})\otimes_{\mathbb{Z}}H^1(E_2,\mathbb{Z})\bigr)\bigr), \] where the first three classes are \(\mathbb{Q}\)-rational and \(\psi\)-invariant. The K\"unneth summand is identified as an abelian group with \(\operatorname{Hom}_{\overline{\mathbb{Q}}}(E_1,E_2)\) via \(f\mapsto Z_f:=[\Gamma_f]-D_1-(\deg f)D_2\) (with \(\Gamma_f\subset A\) the graph of \(f\); in particular, \(f\mapsto Z_f\) is additive, so \(Z_{-f}=-Z_f\)), satisfying \[ \sigma(Z_f)=Z_{{}^\sigma f}\quad(\sigma\in G_{\mathbb{Q}}),\qquad \psi^*(Z_f)=Z_{\psi_2^{-1}\circ f\circ\psi_1}. \]

\bigskip \noindent\textbf{Proposition 5.11.} Fix \(a\in\mathbb{Q}^\times\). \begin{enumerate} \item[\textup{(1)}] For \(A=E_a\times E_b\) (\(b\in\mathbb{Q}^\times\)) equipped with \(\psi:=\alpha_3\times\mathrm{id}_{E_b}\), the fourfold \(X=\mathrm{Kum}_2(A)/\mathbb{Q}\) admits a faithful non-symplectic automorphism of prime order \(m=d_*=3\) in Case~B of Definition~2.1, with \(r_0=r_{\mathrm{alg}}(0)=3\) and \(\Delta_\psi=2\). On \(V_{\mathrm{alg}}[[1]]\), the representation \(\varrho_1\) of Proposition~5.9(1) is a character of \(G_K\) of exact order \(e=[K(\sqrt[6]{b/a}):K]\), and \(\operatorname{Im}(\rho_{\ell,[1]})\cong D_e\). In particular: \begin{itemize} \item for \(b=a\), one has \(e=1\), \(\operatorname{Im}(\rho_{\ell,[1]})\cong D_1\cong C_2\), \(L(V_{\mathrm{alg}}[[1]],s)=\zeta_K(s)\), and \(\mathrm{ord}_{s=1}L(V_{\mathrm{alg}},s)=4\), attaining the upper bound of Theorem~5.1(1) (and explicitly realising Example~3.6(ii)); \item for \(b=8a,4a,2a\), one has \(e=2,3,6\), respectively, realising \(\operatorname{Im}(\rho_{\ell,[1]})\cong D_2,D_3,D_6\) and \(\mathrm{ord}_{s=1}L(V_{\mathrm{alg}},s)=3\), attaining the lower bound of Theorem~5.1(1) with \(\Delta_\psi=2>0\). \end{itemize} \item[\textup{(2)}] Replacing \(E_b\) by the elliptic curve \(E'\colon y^2=x^3-x\) (which has complex multiplication by \(\mathbb{Z}[i]\)) with \(\psi:=\alpha_3\times\mathrm{id}_{E'}\) yields a fourfold \(X=\mathrm{Kum}_2(E_a\times E')/\mathbb{Q}\) with \(m=d_*=3\) in Case~B, \(r_0=3\), \(\Delta_\psi=0\), \(F=\mathbb{Q}\), and \(L(V_{\mathrm{alg}},s)=\zeta(s)^3\). \end{enumerate}

\medskip \noindent\textbf{Proof.} Since \({}^\tau\psi={}^\tau\alpha_3\times\mathrm{id}=\alpha_3^{-1}\times\mathrm{id}=\psi^{\chi(\tau)}\), the induced action of \(\psi\) on \(X\) satisfies the Case~B conjugation law of Definition~2.1. On \(H^2(X,\mathbb{C})\), the classes \(D_1,D_2,\delta\) have eigenvalue \(1\), while on \(H^1(E_a)\otimes H^1(E_2)\) (letting \(\omega_2\) be a non-zero invariant differential on \(E_2\)) we have \[ \psi^*(\omega_a\wedge\omega_2)=\zeta_3(\omega_a\wedge\omega_2),\quad \psi^*(\omega_a\wedge\overline{\omega_2})=\zeta_3(\omega_a\wedge\overline{\omega_2}), \] and eigenvalue \(\zeta_3^2\) on their complex conjugates. Hence \(\psi\) acts faithfully of order \(m=3\) with non-symplectic order \(d_*=3\), \(H^2(X,\mathbb{Z})^\psi=\mathbb{Z}D_1\oplus\mathbb{Z}D_2\oplus\mathbb{Z}\delta\) gives \(r_0=r_{\mathrm{alg}}(0)=3\), and \(H^2(X,\mathbb{C})[[1]]=H^1(E_a,\mathbb{C})\otimes_{\mathbb{C}}H^1(E_2,\mathbb{C})\).\\

\textup{(1)} For \(E_2=E_b\), choose \(\lambda\in\overline{\mathbb{Q}}^\times\) with \(\lambda^6=b/a\). The isomorphism \(\phi_\lambda\colon E_a\xrightarrow{\sim}E_b\) given by \(\phi_\lambda(x,y):=(\lambda^2 x,\lambda^3 y)\) generates \(\operatorname{Hom}_{\overline{\mathbb{Q}}}(E_a,E_b)=\mathbb{Z}[\zeta_3]\cdot\phi_\lambda\) of rank \(2\), so \(\Delta_\psi=2\). For \(\sigma\in G_K\), write \(\sigma(\lambda)=\eta(\sigma)\lambda\) with \(\eta(\sigma)\in\mu_6\); writing \(\eta(\sigma)=\zeta_6^r\), one computes \[ {}^\sigma\phi_\lambda(x,y)=(\eta(\sigma)^2\lambda^2 x,\eta(\sigma)^3\lambda^3 y)=(\zeta_3^r\lambda^2 x,(-1)^r\lambda^3 y)=(\phi_\lambda\circ\beta^r)(x,y), \] so \(\sigma(Z_{\phi_\lambda})=Z_{\phi_\lambda\circ\beta^r}\) (and likewise \(\sigma(Z_{\phi_\lambda\circ\alpha_3^s})=Z_{\phi_\lambda\circ\alpha_3^s\circ\beta^r}\) for all \(s\), since \(\alpha_3\) is defined over \(K\) and commutes with \(\beta\)). Since pre-composition by \(\beta^3=[-1]\) sends \(Z_f\) to \(Z_{-f}=-Z_f\) and pre-composition by \(\beta^4=\alpha_3\) coincides with \(\psi^*\) (which acts as \(\zeta_3\) on \(W_1\)), pre-composition by \(\beta\) acts on the one-dimensional \(K\)-space \(W_1\) by \(-\zeta_3=\zeta_6^{-1}\), whence \(\varrho_1(\sigma)=\eta(\sigma)^{-1}\). Thus \(\varrho_1\) has exact order \(e=[K(\lambda):K]=[K(\sqrt[6]{b/a}):K]\), and \(\operatorname{Im}(\rho_{\ell,[1]})\cong D_e\) by Proposition~5.9(1). For \(b/a=1,8,4,2\), the fields \(K(\lambda)\) are \(K\), \(K(\sqrt{2})\), \(K(\sqrt[3]{2})\), and \(K(\sqrt[6]{2})\) of degrees \(e=1,2,3,6\) over \(K\) (as \(x^2-2\) and \(x^3-2\) are irreducible over \(K=\mathbb{Q}(\sqrt{-3})\)). By Definition~2.10, \(L(V_{\mathrm{alg}}[[1]],s)=L_K(\varrho_1,s)\), which equals \(\zeta_K(s)\) when \(e=1\) (contributing \(1\) to the pole at \(s=1\)) and is holomorphic and non-vanishing at \(s=1\) when \(e>1\) (contributing \(0\)). Combining with \(r_{\mathrm{alg}}(0)=3\) yields the stated pole orders.\\

\textup{(2)} Since \(E_a\) and \(E'\) have complex multiplication by the non-isomorphic imaginary quadratic fields \(\mathbb{Q}(\sqrt{-3})\) and \(\mathbb{Q}(i)\), they are not isogenous over \(\overline{\mathbb{Q}}\), so \(\operatorname{Hom}_{\overline{\mathbb{Q}}}(E_a,E')=0\). Hence \(\mathrm{NS}(X_{\overline{\mathbb{Q}}})=\mathbb{Z}D_1\oplus\mathbb{Z}D_2\oplus\mathbb{Z}\delta\), giving \(\Delta_\psi=0\), \(F=\mathbb{Q}\), and \(L(V_{\mathrm{alg}},s)=\zeta(s)^3\). \textbf{Q.E.D.}

\bigskip We next realise a composite mixed-type action (\(1<d_*<m\)) exhibiting an intermediate cyclotomic obstruction strictly larger than the transcendental sector field.

\medskip \noindent\textbf{Proposition 5.12.} For any \(a,b\in\mathbb{Q}^\times\), let \(X=\mathrm{Kum}_2(E_a\times E_b)/\mathbb{Q}\) be equipped with the product automorphism \(\psi:=\alpha_6\times\alpha_3\). Then \(\psi\) defines a faithful mixed-type action of composite order \(m=6\) and non-symplectic order \(d_*=2\) in Case~B of Definition~2.1, with orbit dimensions \[ r(1)=3,\qquad r(2)=2\ (\Delta_\psi=0),\qquad r(3)=0,\qquad r(6)=2. \] In particular, for every \(a,b\in\mathbb{Q}^\times\): \begin{enumerate} \item[\textup{(1)}] the transcendental complement is \(V_{\mathrm{tr}}=H^2(X_{\overline{\mathbb{Q}}},\overline{\mathbb{Q}}_\ell(1))[[3]]\) (with transcendental sector field \(\mathbb{Q}(\zeta_{d_*})=\mathbb{Q}\)), whereas the intermediate orbit \([1]\) of order \(d_1=6\) is purely algebraic and forces the strictly larger intermediate cyclotomic subfield \(\mathbb{Q}(\zeta_6)\subset F\) of Theorem~5.5(2); \item[\textup{(2)}] the multi-level sandwich bound (5.4) of Theorem~5.5(2) reads \[ 3\le\mathrm{ord}_{s=1}L(V_{\mathrm{alg}},s)\le \frac{3}{\varphi(1)}+0+\frac{2}{\varphi(6)}+\frac{0}{\varphi(2)}=4, \] with the upper bound \(4\) attained for \(b=a\) and the lower bound \(3\) attained for \(b\in\{8a,4a,2a\}\). \end{enumerate}

\medskip \noindent\textbf{Proof.} Since \({}^\tau\alpha_6=\alpha_6^{-1}\) and \({}^\tau\alpha_3=\alpha_3^{-1}\), we have \({}^\tau\psi=\psi^{-1}=\psi^{\chi(\tau)}\), so \(\psi\) satisfies Case~B of Definition~2.1 for \(m=6\). On \(H^2(X,\mathbb{C})\), the three \(\mathbb{Q}\)-rational classes \(D_1,D_2,\delta\) lie in the trivial sector \([0]\) (\(r(1)=3\), \(r_{\mathrm{alg}}(0)=3\)). On \(H^1(E_a)\otimes H^1(E_b)\), the formulae \(\alpha_6^*(\omega_a)=\zeta_6\omega_a\) and \(\alpha_3^*(\omega_b)=\zeta_6^2\omega_b\) give \begin{align*} \psi^*(\omega_a\wedge\omega_b)&=\zeta_6\cdot\zeta_6^2\,(\omega_a\wedge\omega_b)=-\omega_a\wedge\omega_b,\\ \psi^*(\omega_a\wedge\overline{\omega_b})&=\zeta_6\cdot\zeta_6^{-2}\,(\omega_a\wedge\overline{\omega_b})=\zeta_6^{-1}(\omega_a\wedge\overline{\omega_b}), \end{align*} with conjugate eigenvalues \(-1\) on \(\overline{\omega_a}\wedge\overline{\omega_b}\) and \(\zeta_6\) on \(\overline{\omega_a}\wedge\omega_b\). Thus \(\psi\) acts faithfully of order \(m=6\) with non-symplectic order \(d_*=2\) on \(H^{2,0}(X)\), and the orbit dimensions are \(r(1)=3\), \(r(2)=2\), \(r(3)=0\), and \(r(6)=2\).\par
Since \(H^{2,0}(X)\oplus H^{0,2}(X)\subset H^2(X,\mathbb{C})[[3]]\) already has dimension \(2=r(2)\), it follows that \(V_{\mathrm{tr}}=H^2(X_{\overline{\mathbb{Q}}},\overline{\mathbb{Q}}_\ell(1))[[3]]\) and \(\Delta_\psi=0\), while the two-dimensional algebraic summand \(c_1(\operatorname{Hom}_{\overline{\mathbb{Q}}}(E_a,E_b)\otimes_{\mathbb{Z}}\overline{\mathbb{Q}}_\ell)\) coincides with the purely algebraic orbit sector \(V_{\mathrm{alg}}[[1]]\) of order \(d_1=6\). (Directly on graphs, \(\alpha_3^{-1}\circ\phi_\lambda\circ\alpha_6=\phi_\lambda\circ\beta\) has order \(6\).) Part~\textup{(1)} now follows from Theorem~5.5(1)--(2). Since the \(G_K\)-action on \(\operatorname{Hom}_{\overline{\mathbb{Q}}}(E_a,E_b)\) is identical to that in Proposition~5.11(1), the sector \(V_{\mathrm{alg}}[\zeta_6^1]\) carries a \(G_K\)-character of exact order \(e=[K(\sqrt[6]{b/a}):K]\), contributing \(1\) to \(\mathrm{ord}_{s=1}L(V_{\mathrm{alg}},s)\) when \(b=a\) (\(e=1\)) and \(0\) when \(b\in\{8a,4a,2a\}\) (\(e\in\{2,3,6\}\)). This yields part~\textup{(2)}. \textbf{Q.E.D.}

\section{Extensions and Outlook}

We conclude by recording the analytic functional equation for the sector Artin \(L\)-functions and outlining extensions of the symmetry-adapted decomposition to the transcendental part of cohomology and related cycle problems.\par
First, because each sector \(V_{\mathrm{alg}}[\zeta_m^k]\) (in Case~A) or orbit sector \(V_{\mathrm{alg}}[[k]]\) (in Case~B) is an Artin representation of \(G_{\mathbb{Q}}\) of motivic weight \(0\), its completed \(L\)-function has functional equation centre \(s\leftrightarrow 1-s\). Specifically, for any \(G_{\mathbb{Q}}\)-stable sector or grid summand \(W\subset V_{\mathrm{alg}}\) of dimension \(d=\dim_{\overline{\mathbb{Q}}_\ell}W\) and Artin conductor \(N_W\), let \(L(W,s)\) denote its full global Artin \(L\)-function (with the Euler factor at \(p=\ell\) included via the finite Galois quotient of Lemma~3.1) and define the completed \(L\)-function \[ \Lambda(W,s):=N_W^{s/2}\Gamma_{\mathbb{R}}(s)^{d_+}\Gamma_{\mathbb{R}}(s+1)^{d_-}L(W,s), \] where \(\Gamma_{\mathbb{R}}(s)=\pi^{-s/2}\Gamma(s/2)\) and \(d_++d_-=d\) are the dimensions of the \(+1\) and \(-1\) eigenspaces of Galois complex conjugation on \(W\). By Brauer's induction theorem, \(\Lambda(W,s)\) admits meromorphic continuation to \(\mathbb{C}\) and satisfies the standard weight-\(0\) functional equation \[ \Lambda(W,s)=w(W)\,\Lambda(W^\vee,1-s), \] where \(W^\vee\) is the contragredient representation and \(w(W)\in\mathbb{C}^\times\) (\(|w(W)|=1\)) is the Artin root number, with a pole at \(s=1\) of order \(\dim_{\overline{\mathbb{Q}}_\ell}W^{G_{\mathbb{Q}}}\) [17]. Whenever \(W\) decomposes into monomial representations (as in Examples~3.6 and~5.4 and Propositions~5.11--5.12), or in the tetrahedral setting of Theorem~5.10, holomorphy away from \(s=1\) also holds unconditionally. Since \(V_{\mathrm{alg}}\) arises from the integral lattice \(\mathrm{NS}(X_{\overline{\mathbb{Q}}})\), the contragredient pairs opposite sectors \(\bigl(V_{\mathrm{alg}}[\zeta_m^k,\rho]\bigr)^\vee\cong V_{\mathrm{alg}}[\zeta_m^{-k},\rho^\vee]\) in Case~A (as illustrated by the conjugate pair \(L(s,\eta)\) and \(L(s,\overline{\eta})\) in Example~5.4(b)): complex conjugation on the scalar factor \(\mathbb{C}\) (under \(\overline{\mathbb{Q}}_\ell\cong\mathbb{C}\)) fixes \(\mathrm{NS}(X_{\overline{\mathbb{Q}}})\) pointwise and sends \(P_k Q_\rho\) to \(P_{-k} Q_{\rho^\vee}\), while the complex conjugate of a finite-group representation is isomorphic to its contragredient. In Case~B, by contrast, each orbit sector \(V_{\mathrm{alg}}[[k]]\) is self-dual because \(-1\in\operatorname{Im}(\chi)\) (as in Example~3.6(ii), Theorem~5.5, and Propositions~5.11--5.12), in agreement with the induced structure of Proposition~2.6 and the geometric orthogonality of Remark~2.3.\par
Second, on the full second \'etale cohomology \(H^2(X_{\overline{\mathbb{Q}}},\overline{\mathbb{Q}}_\ell(1))=V_{\mathrm{alg}}\oplus V_{\mathrm{tr}}\), the \(\mu_m\)-action preserves both \(V_{\mathrm{alg}}\) and its transcendental complement \(V_{\mathrm{tr}}\). The projectors \(\{P_k\}_{k\in\mathbb{Z}/m\mathbb{Z}}\) therefore induce a parallel cyclotomic decomposition on the transcendental part: \[ V_{\mathrm{tr}}=\bigoplus_{k\in\mathbb{Z}/m\mathbb{Z}}V_{\mathrm{tr}}[\zeta_m^k],\qquad V_{\mathrm{tr}}[\zeta_m^k]:=P_k\,V_{\mathrm{tr}}, \] whose sectors in Case~A (or orbit sectors \(V_{\mathrm{tr}}[[k]]\) in Case~B) are continuous \(G_{\mathbb{Q}}\)-subrepresentations. Because the proofs of Proposition~2.6 and Lemma~2.9 rely only on the conjugation relation \(\tilde\rho_\ell(\sigma)P_k\tilde\rho_\ell(\sigma)^{-1}=P_{\chi(\sigma)^{-1}k}\) and not on finiteness of the Galois image, in Case~B each transcendental orbit sector \(V_{\mathrm{tr}}[[k]]\cong\operatorname{Ind}_{G_{K_k}}^{G_{\mathbb{Q}}}(V_{\mathrm{tr}}[\zeta_m^k])\) inherits the same induced structure and arithmetic-progression trace vanishing at good primes \(p\nmid m\ell\) with \(p\not\equiv 1\pmod{d_k}\). In particular, for a projective hyperk\"ahler variety as in Theorem~5.5 and Proposition~5.6, the single-cell support \(V_{\mathrm{tr}}=V_{\mathrm{tr}}[[k_*],\mathbf{1}]\) implies that the entire transcendental representation is induced from the \(G_{K_{k_*}}\)-subrepresentation \(V_{\mathrm{tr}}[\zeta_m^{k_*}]\) of dimension \(\dim_{\overline{\mathbb{Q}}_\ell}V_{\mathrm{tr}}/\varphi(d_*)\), and its Frobenius trace \(\operatorname{Tr}(\mathrm{Frob}_p\mid V_{\mathrm{tr}})\) vanishes at all good primes \(p\nmid m\ell\) with \(p\not\equiv 1\pmod{d_*}\). For a projective hyperk\"ahler variety with \(b_2(X)>3\), the Galois image on \(V_{\mathrm{tr}}\) is necessarily infinite: if it were finite, then \(G_E\) would act trivially on \(V_{\mathrm{tr}}\) for some finite extension \(E/\mathbb{Q}\), giving \(\dim_{\overline{\mathbb{Q}}_\ell}V_{\mathrm{tr}}^{G_E}=\dim_{\overline{\mathbb{Q}}_\ell}V_{\mathrm{tr}}\ge 2\) and contradicting \(V_{\mathrm{tr}}^{G_E}=0\) from Andr\'e's theorem on the codimension-one Tate conjecture [1]. Thus \(L(V_{\mathrm{tr}},s)\) is not of Artin type; nevertheless, decomposing \(V_{\mathrm{tr}}\) into eigenspaces of finite automorphism groups reduces the dimension of the constituent Galois representations and isolates specific Hodge-theoretic pieces, for which Markman's determination of monodromy groups for generalised Kummer varieties [15] provides a natural framework. Investigating the corresponding crystalline and \(p\)-adic Hodge structures on \(V_{\mathrm{tr}}\)---such as Newton polygons and supersingular behaviour at primes \(p\not\equiv 1\pmod{d_*}\) via \(p\)-adic comparison and cohomology methods [4, 12, 13]---is left to future work.\par
Finally, the symmetry-adapted decomposition is complementary to existing verifications of the standard conjectures on algebraic cycles. Charles--Markman [7] established the standard conjectures for holomorphic symplectic varieties of \(K3^{[n]}\) deformation type using monodromy and tautological cycle constructions, while Floccari--Varesco [11] established the Hodge and Tate conjectures in all codimensions for four-dimensional generalised Kummer varieties, and the Hodge conjecture for the subalgebra generated by \(H^2\) in higher-dimensional generalised Kummer varieties. Since \(\dim H^{2,0}(X)=1\), \(b_2(X)=7>3\) (so that [1] applies), and the Fujiki relation \(D^{2n}=c_X q_X(D)^n\) hold for \(\mathrm{Kum}_n(A)\) in every dimension \(2n\) (\(n\ge 2\)) [3], both layers of Theorem~5.1 and the rank, Galois image, and holomorphy analysis of Section~5.4 (together with the explicit constructions of Section~5.5) extend directly to higher-dimensional generalised Kummer varieties \(\mathrm{Kum}_n(A)\) (\(n\ge 3\)). Meanwhile, the divisor-stratified Hodge allocation, cyclotomic obstructions, and full-cohomology concentration of Theorem~5.5(1)--(3) (with part~(3) requiring only \(b_2(X)>3\)) and the grid confinement of Proposition~5.6 hold unconditionally across all known hyperk\"ahler deformation classes; obtaining explicit numerical bounds on the sector invariants \(r_{\mathrm{alg}}(0)\) and \(r(d_k)\) in higher dimensions then reduces to pairing Theorem~4.6 and Theorem~5.5 with lattice-theoretic classifications of finite automorphisms [5, 6]. 

\section{Ethical Statement}

\subsection{Conflict of Interest}

The author declares that there are no financial or non-financial conflicts
of interest that could have influenced the research or the preparation
of the manuscript.

\subsection{Data Availability}

The findings of this study are based on theoretical results and mathematical
proofs presented within the article. No external data or code were
used in this research.

\subsection{Funding}

This research received no specific grant from any funding agency in
the public, commercial, or not-for-profit sectors.

\subsection{Author Contributions}

The author is responsible for the conception of the study, the development
of the theoretical framework, the mathematical proofs, and the writing
of the manuscript.
\begin{center}
\medskip{}
\par\end{center}

\end{document}